\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,etoolbox,float}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{xurl}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\definecolor{deep}{RGB}{25,74,94}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\sph}{(S^2)^3}

\newcommand{\src}{\mathcal M}
\newcommand{\M}{\mathcal M}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\KSp}{\mathrm{KSp}}
\newcommand{\KU}{\mathrm{KU}}
\newcommand{\PP}{\mathbf P}

\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Fh}{\overline H}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{research}{Question}

\title[Mapping degrees and decision problems]{Mapping degrees to products of spheres and decision problems for closed manifolds}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Mapping degrees to products of spheres and decision problems for closed manifolds}}

\newcommand{\wtM}{\widetilde M}
\AtBeginEnvironment{theorem}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{research}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\begin{document}
\begin{abstract}
For $r\ge3$ the degree sets of maps to $(S^2)^r$ are exactly the computably enumerable subsets of $\mathbb Z$ containing zero and closed under integer multiples. Simply connected stably parallelizable sources with fixed Betti numbers suffice. For three factors we prescribe the prime part with $b_2\le873$, realize independent positive left computably enumerable lower and upper densities subject to their order, and classify the simultaneous finite completions for stably parallelizable simply connected sources with free cohomology and $b_3=0$. A fixed pair realizes the jump of an oracle by localization. The construction survives the rational Hodge--Riemann conditions. We give decision procedures for equal Betti numbers with fixed simply connected source and for mapping tori with equal fibre Betti numbers. In particular a closed manifold with infinite cyclic fundamental group and finitely generated homology upstairs has recursive self-degrees.
\end{abstract}
\maketitle
\tableofcontents

\part{Integral degree sets}

\section{Which sets are mapping degrees?}\label{s232:sec1}
Let \(D(M,N)=\{\deg f\mid f:M\to N\}\) for oriented closed connected manifolds of the same dimension. A degree \(d\) is characterized by \(f_*[M]=d[N]\). Write \(N_r=(S^2)^r\) and \(\src\) for the class of closed simply connected smooth stably parallelizable six-manifolds with free integral cohomology and \(b_3=0\). Every member of \(\src\) has zero odd cohomology and is rationally formal \cite{Miller}.
\begin{theorem}\label{s232:thm:all}
Fix \(r\geq3\). For \(S\subseteq\Z\) the following are equivalent.
\begin{enumerate}
\item \(S=D(W,N_r)\) for some oriented closed connected topological \(2r\)-manifold.
\item \(0\in S\), a program enumerates \(S\), and \(ns\in S\) whenever \(n\in\Z\) and \(s\in S\).
\item \(S=D(M\times (S^2)^{r-3},N_r)\) for some \(M\in\src\).
\end{enumerate}
The Betti numbers of \(M\) can be fixed independently of \(S\).
\end{theorem}
Necessity follows from the constant map, the enumerability theorem of L\"oh and Uschold \cite[Proposition A.1]{LU} for closed topological manifolds, and the degree-\(n\) self-map of one target factor. The converse is proved below. In particular, for any enumerable set \(A\) of primes, the positive degrees can be precisely the positive integers divisible by some \(p\in A\). Every power of an omitted prime then remains omitted. The theorem answers the mapping-degree realization problem of Neofytidis, Wang and Wang for this series of fixed targets. Earlier work realized all finite sets containing zero, many infinite sets and, in particular, the nonnegative composites \cite{CMV,CMVV,NSTWW}. The construction here permits uniform choice on the entire divisibility order.

\begin{center}
\begin{tabular}{@{}p{.26\linewidth}p{.64\linewidth}@{}}
\toprule
Setting & Conclusion\\\midrule
One or two spheres & The possibilities are \(\Z\) for one sphere and \(\{0\},2\Z,\Z\) for two.\\[2pt]
Three or more spheres & Exactly the enumerable sets containing zero and closed under multiples (Theorem~\ref{s232:thm:all}).\\[2pt]
Subrings of \(\Q\) & Existence of a degree-one map realizes all enumerable positive finite conditions on the inverted primes (Theorem~\ref{s232:thm:local}).\\[2pt]
One fixed pair & Integral membership is decidable. Suitable localizations realize the jump of each oracle (Theorem~\ref{s232:thm:jump}).\\\bottomrule
\end{tabular}
\end{center}
For two factors, the degrees are the pairings of integral isotropic vectors for the intersection form of the four-dimensional source. Every square-zero class in degree two is spherical in dimension four, since a quaternionic line there is classified by its second Chern class. A definite form gives zero. The odd unimodular form of signature \((1,1)\) gives \(2\Z\). Every other indefinite unimodular form has two isotropic vectors of pairing one. In an even form they span a hyperbolic plane; in an odd diagonal form choose two isotropic vectors sharing one coordinate and using distinct coordinates of the opposite sign. Torsion does not affect the intersection number. For one factor a disk collapse has degree one.

\section{When an integral class is pulled back from the sphere}\label{s232:sec2}
\begin{lemma}\label{s232:lem:spherical}
Let \(M\) be a closed simply connected spin six-manifold and \(a\in H^2(M;\Z)\). Then \(a=f^*u\) for some \(f:M\to S^2\), where \(u\) is the positive generator, if and only if
\[
a^2=0,\qquad \langle p_1(TM)a,[M]\rangle\equiv0\pmod {48}.
\]
In particular on a member of \(\src\) every integral square-zero class is pulled back from \(S^2\).
\end{lemma}
\begin{proof}
Choose a complex line \(L\) with \(c_1(L)=a\). Up to the sign of the sphere generator, realized by a self-map, this is a pullback from \(\mathbb {CP}^1\) precisely when it embeds in the trivial complex two-plane bundle. Equivalently the quaternionic line \(qL\), with underlying complex bundle \(L\oplus\overline L\), is trivial. A unitary trivialization with the determinant fixed gives a symplectic trivialization. Stabilization \(B\mathrm{Sp}(1)\to B\mathrm{Sp}\) induces a bijection on bundles over a six-complex: the first fibre in the stabilization is \(S^7\). Put \(b=q(L-1)\in\widetilde {K\mathrm{Sp}}^0(M)\). Its edge class in degree four is \(c_2=-a^2\). If this vanishes, the Atiyah--Hirzebruch filtration places \(b\) in filtration five, and \(H^5(M;\F_2)=0\) by duality and simple connectivity. Thus it lies in the top filtration. This is a quotient of \(H^6(M;\F_2)\) and is the image of the quaternionic \(K\)-class supported on a disk. The spin pushforward detects this class: the composite from the disk to \(M\) to a point is the coefficient Thom isomorphism by excision. Its value is in \(K\mathrm{Sp}^{-6}(\mathrm{pt})=\Z/2\).
 
Quaternionification commutes with the spin pushforward (complexification of the real spin Thom class gives the complex Thom class). On degree \(-6\) coefficients, quaternionification takes the complex index to its reduction modulo two by Bott periodicity. The spin index theorem therefore gives
\[
 p_!(b)=\left\langle \widehat A(TM)(\operatorname{ch}L-1),[M]\right\rangle \pmod2
       =\frac{\langle4a^3-p_1(TM)a,[M]\rangle}{24}\pmod2 .
\]
With \(a^2=0\), this vanishes precisely under the displayed congruence. The top-filtration calculation then implies \(b=0\). For the quaternionic index in dimension six compare Atiyah--Rees \cite{AR} and Gahlen \cite[\S7]{Gahlen}. Li, Pan and Wu describe the secondary obstruction in the simply connected spin case by a cohomology operation \cite[Proposition 4.4]{Li}.
\end{proof}
The modulus also has a geometric interpretation. A regular point inverse of \(f\) is a spin four-manifold with trivialized normal bundle. Rokhlin's theorem makes its signature a multiple of \(16\), while the signature theorem identifies three times its signature with \(\langle p_1(TM)a,[M]\rangle\).

\section{From quadrics to top-dimensional degree}\label{s232:sec3}
Let \(X\) be a free integral lattice of rank \(s\), let \(q_1,\ldots,q_m\) be integral homogeneous quadrics and \(\ell:X\to\Z\) a linear form. Write
\[
V=\{x\in X:q_1(x)=\cdots=q_m(x)=0\}.
\]
\begin{theorem}\label{s232:thm:transfer}
There exists \(M\in\src\) with \(D(M,\sph)=\ell(V)\). Conversely every \(D(M,\sph)\) for \(M\in\src\) is a linear image of the integral zero set of homogeneous quadrics.
\end{theorem}
\begin{proof}
Use integer coordinates \((x,u,v,y_1,\ldots,y_m,z)\) on the degree-two lattice. Choose its symmetric triple form \(\mu\) by its diagonal cubic
\[
 G=6uv\ell(x)+24\left(\sum_{j=1}^m y_j q_j(x)+z\sum_{j=1}^m y_j^2+z^3\right).
 \tag{1}\label{s232:eq:cubic}
\]
The polarization of the second summand has even integral coefficients and its diagonal is divisible by six. The first summand has integral coefficients after polarization, with \(\mu(e_u,e_v,x)=\ell(x)\). It takes even values when two inputs coincide, and its diagonal is divisible by six. Hence Wall's congruences \(\mu(a,a,b)\equiv\mu(a,b,b)\pmod2\) and \(4\mu(a,a,a)\equiv p_1(a)\pmod {24}\) hold with \(p_1=0\). Wall's realization theorem gives a simply connected closed spin manifold with this lattice, free homology, \(b_3=0\) and \(p_1=0\) \cite{Wall}. Its stable tangent bundle is trivial because \(H^4(M;\Z)\) is torsion-free and \(p_1/2\) classifies the stable spin bundle through dimension six.

By duality, \(a^2=0\) exactly when the gradient of \(G\) vanishes at \(a\). The \(z\)-derivative gives \(\sum y_j^2+3z^2=0\), hence \(y=z=0\). The derivatives in \(y\) give \(q_j(x)=0\), and the remaining derivatives give
\[
 v\ell(x)=u\ell(x)=0,\qquad uv\ell=0\quad\text{in }X^* .
\]
If \(\ell\ne0\), at most one of the three numbers \(\ell(x),u,v\) can be nonzero. If \(\ell=0\), all triple evaluations on square-zero classes are zero, as required. The target volume generator is the product of the three sphere generators. By Lemma~\ref{s232:lem:spherical} its pullbacks have evaluations exactly \(\mu(a,b,c)\) for integral square-zero \(a,b,c\). In any nonzero evaluation the three vectors have, in some order, distinct nonzero observable coordinates \(\ell(x),u,v\). All terms of the second summand of (1) then vanish. The first contributes the product of those three integers with coefficient one. This product belongs to \(\ell(V)\) because \(V\) is closed under integer scaling. Conversely, for each \(x\in V\) evaluate on \((x,0,\ldots,0),e_u,e_v\) to obtain \(\ell(x)\).

For the converse, start with \(\mu\) on \(H=H^2(M;\Z)\). Use a variable \(Z\in H^{\otimes3}\) and impose all two-by-two minors of its three matrix flattenings. A nonzero integral solution has the form \(k a\otimes b\otimes c\) with primitive integral \(a,b,c\) and \(k\in\Z\). Indeed first factor over \(\Q\), choose primitive integer directions and use the fact that their tensor product has relatively prime coordinates. For each slot and each fixed pair of indices in the other two slots, impose the cup-square quadrics on that coordinate slice. On a nonzero pure tensor these impose \(a^2=b^2=c^2=0\), since each slot has a slice equal to a nonzero integer multiple of its vector. Evaluation by the linear form \(\mu(Z)\) recovers exactly the degrees, including zero, since an integer scalar can be absorbed into any factor.
\end{proof}

\section{Integral inputs with rational witnesses}\label{s232:sec4}
\begin{lemma}\label{s232:lem:lifts}
Let \(E\subseteq\Z^k\) be computably enumerable. There is a finite polynomial system with integer coefficients, free input \(t=(t_1,\dots,t_k)\), and auxiliaries \(w\) with the following properties:
\[
  \{t\in\Q^k:\exists w\in\Q^m\ F(t,w)=0\}
  =E=
  \{t\in\Z^k:\exists w\in\Z^m\ F(t,w)=0\}.
\]
There is one fixed presentation for the universal enumerable relation with an additional input giving the index of its enumerator.
\end{lemma}
\begin{proof}
By Davis--Putnam--Robinson--Matiyasevich \cite{DPRM}, integer witnesses define \(E\) among integer inputs. Apply Bhargava--Burungale's Theorem A \cite{BB} to require each input and each of those original witnesses to be an integer over \(\Q\). The resulting rational system is sound on every rational point. To obtain witnesses over \(\Z\) for its accepted integral inputs, use Miller's denominator construction \cite[Lemma 6.1]{RM}: replace its rational auxiliaries jointly by \(u_i/D\), where
\[
 D=1+z_1^2+z_2^2+z_3^2+z_4^2,
\]
and clear denominators. This denominator is strictly positive on rational tuples. A given rational witness has a common positive integral denominator \(D\); Lagrange's four-square theorem represents \(D-1\), and then all the numerators are integers. The same proof with a universal enumerable relation gives the last assertion. Integer indices can be specialized as coefficients throughout.
\end{proof}
Homogenization alone permits solutions on $h=0$ that do not arise by rescaling an affine witness. The following two rows show why one extra quadratic per output suffices. Here $h$ is the homogenizing coordinate and $t_i$ is an output.
\[
\begin{array}{c|c|l}
 & h v_i=t_i^2 & \text{output on an integral point}\\ \hline
 h=0 & t_i^2=0 & t_i=0\text{ for each }i\\
 h\ne0 & v_i/h=(t_i/h)^2 & t=h(t/h),\quad t/h\in E .
\end{array}
\]
In the second row the affine witness can have denominators. Lemma~\ref{s232:lem:lifts} guarantees that its output $t/h$ is integral. Closure under common integer scaling then gives precisely the required implication for $t$.

\begin{proposition}\label{s232:prop:cone}
For every \(k\ge1\), the integer-linear images in \(\Z^k\) of integral zeros of finite homogeneous quadratic systems are precisely the computably enumerable sets containing zero and closed under common integer scaling.
\end{proposition}
\begin{proof}
The defining equations give necessity by enumeration and scaling. For sufficiency, write the system in Lemma~\ref{s232:lem:lifts} using addition and multiplication gates, then homogenize with a coordinate \(h\). For instance, \(z=xy\) becomes \(hz=xy\), and \(z=x+y\) becomes \(h(z-x-y)=0\). Constants and output equalities are homogenized in the same way. At \(h=1\) all true integral witnesses extend to integral values at every gate. Add one homogeneous quadratic equation per output,
\[
                  h v_i=t_i^2\qquad (1\le i\le k).
\]
An integral zero with \(h=0\) has \(t=0\). If \(h\ne0\), division of all coordinates by \(h\) gives an affine rational solution. Thus \(t/h\in E\subseteq\Z^k\), and \(t=h(t/h)\in E\) by closure under common scaling. Conversely every \(t\in E\) lifts at \(h=1\), using \(v_i=t_i^2\). Coordinate projection gives exactly \(E\). Using the universal presentation fixes the number of gates, coordinates and equations for fixed \(k\).
\end{proof}
For \(k=1\), Theorem~\ref{s232:thm:transfer} now realizes \(E\) as ordinary degrees to \(N_3\); Wall's data in that construction give the fixed Betti numbers. This is the sole arithmetic use of the recent preprint \cite{BB}. The integral quadratic realization, the ringwise polynomial correspondence below and the sphere-factor cancellation admit proofs without this input.

\begin{proposition}\label{s232:prop:cancel}
For any closed connected oriented \(2n\)-manifold \(W\) with \(n\ge1\) and any \(j\ge0\),
\[
 D(W\times (S^2)^j,N_{n+j})=D(W,N_n).
\]
\end{proposition}
\begin{proof}
It suffices to add one sphere. A pullback of a sphere generator from \(W\times S^2\) has the form \(a+bu\) in degree two, where \(u\) comes from the final factor. Since its square vanishes, the mixed K\"unneth component gives \(2ba=0\). Over \(\Q\) every such class therefore comes entirely from \(W\) or entirely from the added sphere. A nonzero top-degree product uses that sphere exactly once, with integral coefficient \(b\). The other factors restrict to genuine sphere maps on \(W\), so the result is \(b\) times a degree in \(D(W,N_n)\). Postcomposition on one sphere absorbs this integer multiple. Product with the identity gives the reverse inclusion. This also proves Theorem~\ref{s232:thm:all} for every \(r\).
\end{proof}

\paragraph{A two-sphere formulation of rational integrality.}
One can also observe a vector of degrees, by restricting a single map \(M\to S^2\) to distinct embedded spheres. Every set in Proposition~\ref{s232:prop:cone} occurs in this way on a member of \(\src\). Indeed, for quadrics \(q_j(x)\) use the Wall cubic \(24\sum y_jq_j(x)\). Every square-zero class projects to \(q(x)=0\) by differentiation in \(y\), and every such \(x\) lifts with \(y=0\). Represent the coordinate projections by integral homology classes and then by pairwise disjoint embedded spheres using Hurewicz and general position. They can be chosen as part of a basis in the construction above.

Already one instance is equivalent, over the classical inputs, to \(\Z\) being Diophantine in \(\Q\). Ask for two marked spheres whose degree vectors are precisely \(\{(a,an):a,n\in\Z\}\). The preceding argument proves existence from that arithmetic hypothesis. Conversely, impose the rational cup-square equations on \(H^2(M;\Q)\), set the first evaluation equal to one, and read the second. An integral multiple of every such rational solution is integral and square-zero, hence spherical by Lemma~\ref{s232:lem:spherical}. Its ratio is an integer by the assumed degree set. Every integer occurs by the vector \((1,n)\). These finite polynomial equations define \(\Z\) in \(\Q\).

\section{Localizing the same pair of manifolds}\label{s232:sec5}
Let \(P\) be any set of primes, \(R_P=\Z[1/p:p\in P]\), and \(M_R,N_R\) the localizations of our simply connected spaces at \(R=R_P\). Write \(D_R\subset R\) for the scalars on top homology of maps between these localized spaces.
\begin{theorem}\label{s232:thm:local}
For \(M\in\src\) and \(N=N_3\),
\[
 D_R(M,N)=\bigcup_{d\in D(M,N)} dR .
\]
As \(M\) varies, the classes of prime sets \(P\) for which \(1\in D_{R_P}(M,N)\) are precisely the computably enumerable unions of conditions \(F\subseteq P\), with \(F\) finite.
\end{theorem}
\begin{proof}
Each localized sphere generator pulls back to an \(R\)-cohomology class of square zero. Its coordinates in the integral degree-two lattice have a common denominator supported on \(P\). Clearing denominators gives an integral class of square zero since \(H^4(M;\Z)\) is free. Lemma~\ref{s232:lem:spherical} realizes that class by a sphere map. Apply this to each of the three factors to see that the localized degree is an integral degree divided by a unit in \(R\). Conversely localize an integral map and postcompose on one factor by any scalar in \(R\), using \(\pi_2((S^2)_R)=R\) and the universal property of localization. Thus degree one occurs exactly when some nonzero integral degree has all its prime factors in \(P\). Enumeration of integral degrees gives one implication. For the other, enumerate the multiples of the squarefree products \(\prod_{p\in F}p\), include zero, and apply Theorem~\ref{s232:thm:all}.
\end{proof}
For a single polynomial \(f\) over \(\Z\), the existence of an \(R_P\)-root is the degree-one locus of a single source, simultaneously for all \(P\). This correspondence is independent of the Diophantine definition of \(\Z\) in \(\Q\). Homogenize the arithmetic circuit of \(f\), read the linear coordinate \(h\), and apply Theorem~\ref{s232:thm:transfer}. An \(R_P\)-root lifts at \(h=1\), and clearing denominators gives an integral solution with \(h\) an \(R_P\)-unit. Conversely divide an integral solution by its unit \(h\). Every source in \(\src\) likewise gives a single polynomial with its degree-one locus: on its integral quadratic presentation impose output one and take the sum of squares of the resulting equations. This identifies the topological loci with the arithmetic loci studied by Russell Miller \cite{RM}.

\begin{corollary}\label{s232:cor:measure}
Suppose each prime is independently inverted with probability $1/2$. The attainable probabilities of a degree-one map are exactly the left computably enumerable reals in $[0,1]$. For $u,v>0$ with $u+v<1$, with $u$ left computably enumerable and $v$ left computably enumerable relative to the halting problem, one source has probabilities $u,v,1-u-v$ respectively for the admitting open set, the interior of its complement and its boundary.
\end{corollary}
\begin{proof}
The measure of an effective open set is the increasing limit of its finite-cylinder measures. Conversely for any left computably enumerable $\alpha$ index the primes by $i\ge0$ and enumerate the finite sets $F$ with $\sum_{p_i\in F}2^{-i-1}>1-\alpha$. The associated increasing open event has probability $\alpha$ because the full random binary sum is uniform on $[0,1]$. Apply Theorem~\ref{s232:thm:local}. For the joint assertion Miller's Theorem~6.9 \cite{RM}, under the Diophantine definition of $\Z$ in $\Q$ from \cite{BB}, realizes the stated measures as those of a polynomial solvability set, its complement interior and its boundary. The polynomial-to-manifold correspondence above preserves that entire subset of the space of rings.
\end{proof}

\begin{research}
What is the smallest second Betti number of a simply connected six-manifold whose degrees to three two-spheres have a nonrecursive prime part?
\end{research}

\begin{corollary}\label{s232:cor:all-rings}
One $M\in\src$ with two fixed disjoint primitive marked spheres has the following property. For every integer polynomial $f_n$ in a fixed effective list and every prime subset $P$, the polynomial has a root over $R_P$ exactly when some map $M_{R_P}\to(S^2)_{R_P}$ has restriction degrees $(1,n)$. The same conclusion holds for any uniformly enumerable sequence of increasing effective opens indexed by $n$.
\end{corollary}
\begin{proof}
For each rational zero tuple of $f_n$, enumerate the product $b$ of the distinct primes dividing its denominators, taking $b=1$ when all coordinates are integral. Put $(kb,kbn)$ in a list for each $k\in\Z$ and include $(0,0)$. This is a computably enumerable set closed under common integer scaling, so Proposition~\ref{s232:prop:cone} and the marked construction following it give its integral vectors on one pair of disjoint spheres. The output coordinates in that proof are part of a basis, so the markings are primitive. The localized restriction vectors are exactly the integral vectors divided by products of inverted primes, by the square-zero and common-denominator argument of Theorem~\ref{s232:thm:local} applied to one sphere-valued map. An integral vector of slope $n$ can thus be divided to $(1,n)$ exactly when its first coordinate is an $R_P$-unit, equivalently when some corresponding $b$ is a unit. The same proof uses finite positive prime supports enumerated for an arbitrary uniformly effective family.
\end{proof}

\begin{theorem}\label{s232:thm:jump}
There are fixed \(M\in\src\), \(N=N_3\), with decidable integral degree membership such that for every oracle \(X\subseteq\mathbb N\) one can uniformly choose a prime set \(P_X\) Turing equivalent to \(X\), for which membership in \(D_{R_{P_X}}(M,N)\) has Turing degree exactly \(\deg_T(X')\). For this pair degree membership over finite-prime localizations is decidable uniformly in the finite set. All degrees occur over every cofinite-prime localization.
\end{theorem}
\begin{proof}
Partition the primes effectively into distinct primes \(d_e\) for program indices, \(b_{i,0},b_{i,1}\) for the two possible oracle answers at \(i\), and \(c_s\) for finite computation transcripts. Use an acceptable numbering with padding. For each valid halting transcript \(s\) of program \(e\) on input \(e\), relative to consistent oracle answers, form the squarefree generator
\[
             g_s=c_s d_e\prod_{(i,v)\ \text{queried in }s} b_{i,v}.
\]
Use only distinct query-answer pairs in this product. The validity of a finite completed transcript is decidable. Let \(S=\{0\}\cup\bigcup_s g_s\Z\), over valid transcripts. To decide integral membership for nonzero \(n\), factor \(|n|\), inspect the finitely many markers \(c_s\) on its prime list, and test divisibility by each corresponding valid \(g_s\). Theorem~\ref{s232:thm:all} realizes \(S\).

Invert every \(c_s\) and precisely the primes \(b_{i,X(i)}\) for the actual oracle answers, leaving every \(d_e\) uninverted. This defines \(P_X\equiv_T X\). Then
\[
             d_e\in D_{R_{P_X}}(M,N)
             \quad\Longleftrightarrow\quad
             \Phi_e^X(e)\text{ halts}.
\]
Indeed, divisibility of \(d_e\) in the localized ring by a generator requires the same program label and exactly compatible replies. A true halting execution gives such a generator. Conversely all localized degrees are enumerable in \(X\) by Theorem~\ref{s232:thm:local}, so the jump decides membership. Rational inputs use their ordinary numerator and denominator codes.

Over a finite-prime localization only finitely many markers divide a proposed nonzero numerator or are inverted, and these exhaust the candidates. For a cofinite set, infinitely many distinct immediate-halting programs without oracle calls have transcripts with pairwise disjoint supports \(\{c_s,d_e\}\). One of these generators is a unit, giving every degree.
\end{proof}
The unrestricted theorem concerns ordinary degrees with a fixed target. For self-maps, nonzero degree can impose additional conditions on the action on the source's homology. The final part proves that for simply connected manifolds with equal Betti numbers, membership in the degree set is decidable.

\part{Effective bounds, densities and retractions}
\section{Prescribing prime degrees}
For closed connected oriented manifolds of the same dimension, write \(D(M,N)=\{\deg f\mid f:M\to N\}\). Fix \(N=\sph\) with its product orientation. Let \(\src\) consist of closed simply connected stably parallelizable smooth six-manifolds with free integral cohomology and \(b_3=0\). These manifolds are rationally formal by Miller's theorem \cite{Miller}.
\begin{theorem}\label{vD24:thm:prime}
For every computably enumerable set \(A\) of positive primes there exists \(M_A\in\src\) such that
\[
D(M_A,N)=\{0\}\ \cup\ \{\pm ab:a,b\in\Z,\ a,b\ge2\}
               \ \cup\ \{\pm p:p\in A\}.
\]
The integral Betti numbers can be chosen to be the same for all \(A\).
\end{theorem}
Thus one fixed pair has an undecidable degree set even when the proposed degree is promised to be prime. Its degree set has natural density one. More generally, if the membership problem for \(A\) has Turing degree \(\mathbf a\), then so does \(D(M_A,N)\), since primality is decidable. Any computably enumerable Turing degree can be encoded by a set of primes via the computable enumeration of the primes. Conversely degree sets of fixed triangulated manifolds are computably enumerable by simplicial approximation, as observed by L\"oh and Uschold \cite[Appendix A]{LU}. The theorem therefore attains every possible computably enumerable degree with this one target.
\begin{corollary}\label{vD24:cor:independence}
There is one pair \((M,N)\) as in Theorem~\ref{vD24:thm:prime} such that for every sound computably axiomatized theory extending elementary arithmetic, infinitely many primes \(p\) are omitted from \(D(M,N)\) and the theory proves neither that a map of degree \(p\) exists nor that no such map exists. Here fixed finite triangulations of the two manifolds serve as constants.
\end{corollary}
\begin{proof}
Use the primes indexed by the diagonal halting set. For each prime \(p\), existence of a map of degree \(p\) is an arithmetic existential statement: a finite subdivision and a simplicial map certify it by a computation on fundamental cycles. True positive instances therefore have finite proofs in elementary arithmetic. For a sound effectively axiomatized theory the primes whose omission it proves form a computably enumerable subset of the omitted primes. If that subset missed only finitely many omitted primes, adjoining those constants would enumerate every omitted prime. The occurring primes are already computably enumerable, so this would decide the halting set. Soundness also excludes proofs asserting a degree that does not occur.
\end{proof}
\section{Integral solutions and degrees free of prime powers}
Call an integer set \(S\) closed under multiples if \(s\in S\) implies \(ns\in S\) for all \(n\in\Z\). All degree sets to \(N\) have this property, because a map of any degree on one sphere factor gives a self-map of \(N\) of that degree.
\begin{theorem}\label{vD24:thm:power}
Fix \(k\ge2\). For sets \(S\subseteq\Z\) containing \(p^k\) for every prime \(p\), the following are equivalent:
\begin{enumerate}
\item \(S=D(M,N)\) for some \(M\in\src\).
\item \(S\) is computably enumerable and closed under multiples.
\end{enumerate}
For fixed \(k\) the integral Betti numbers in (1) may be fixed in advance.
\end{theorem}
\begin{proof}
Necessity follows by enumeration and postcomposition. By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{DPRM}, write \(t\in S\) as a polynomial equation over \(\Z\) with existential integer witnesses. For the uniform assertion use a single Diophantine presentation of the universal enumerable relation \((e,t)\), where \(e\) is an index for an enumerator, and specialize the coefficient \(e\). Signed inputs can be treated by the usual coding of integers in the natural numbers, or by four-square variables for nonnegativity.

Replace the polynomial by its straight-line computation, with variables for the intermediate results. Homogenize its additions, multiplications, constants and output condition in one variable \(h\). This gives homogeneous integral quadrics \(q_j(h,t,w)\) whose integral solutions with \(h=1\) satisfy precisely the original conditions on \(t\) and witnesses \(w\). For instance a multiplication gate gives \(h w=xy\), and \(w=x+y\) gives \(h(w-x-y)=0\).

Set \(d=k+1\), write \(b=(h,t,w)\) and use one integer coordinate \(Z_\alpha\) for each monomial \(b^\alpha\) of degree \(d\). Impose the binomial quadrics of the Veronese cone, which identify products of two coordinates with the same exponent sum. They cut out that cone: sorting monomial factors by exchanges gives the kernel of its monomial parametrization. Additionally impose the linear equations corresponding to \(b^\beta q_j(b)\) for all \(|\beta|=d-2\). Squaring each of the latter equations presents the same integral zero set by homogeneous quadrics. Every nonzero integral solution is
\[
          Z=m\,\nu_d(b),\qquad m\in\Z\setminus\{0\},\quad
          b\in\Z^r\text{ primitive},\quad q_j(b)=0 .
\]
Indeed the Veronese map is a projective isomorphism onto its image over \(\Q\). Choose the primitive integral vector on the corresponding rational line. The coordinates of its Veronese vector have greatest common divisor one, since they include all the pure \(d\)-th powers. Hence the multiplier \(m\) is integral. At least one monomial of degree \(d-2\) is nonzero at \(b\), proving the last condition.

Take \(\ell\) to be the single coordinate corresponding to \(h^k t\). Its value is \(m h^k t\). If \(h=0\) it is zero. If \(|h|=1\), dividing \(b\) by \(h\) gives an integral affine witness and \(t/h\in S\), hence \(m h^kt\in S\). If \(|h|\ge2\), a prime \(p\mid h\) gives \(p^k\mid m h^k t\), which again puts the value in \(S\). In the opposite direction every \(t\in S\) has an integral witness with \(h=m=1\), giving precisely \(t\). Apply Theorem~\ref{s232:thm:transfer}. The number of variables and quadrics in the universal circuit and its Veronese presentation depends only on \(k\), provided we retain redundant or zero equations at specialization. Thus Wall realizes all these sets with the same integral Betti numbers.
\end{proof}
Theorem~\ref{vD24:thm:prime} follows by taking \(k=2\). Its displayed set contains every prime square. Every integer multiple of a composite is zero or a signed composite, and every multiple of a selected prime is zero, composite, or a signed copy of that prime. The case \(k=2\) also prescribes arbitrary enumerable divisibility-closed choices on squarefree numbers; every nonsquarefree nonzero number is already included.

\begin{corollary}\label{vD24:cor:size}
All the prime prescriptions in Theorem~\ref{vD24:thm:prime} occur with $b_2\le873$.
For each fixed $k\ge2$ the realizations in Theorem~\ref{vD24:thm:power} can be chosen with
\[
 b_2\le (2k+1)\,252+113+4.
\]
In particular $b_2\le1377$ suffices simultaneously for any prescribed positive natural density and decision degree in Theorem~\ref{vD24:thm:density}.
\end{corollary}
\begin{proof}
Mishchenko and Treier's universal system \cite[eqs.~(8)--(57)]{MT} uses $50$ affine quadrics with at most $63$ coordinates including a positive input $t$. Fix its parameters for the positive part of $S$. The equation $8x-5=a^2+b^2+c^2$ imposes $x>0$ by the three-square theorem. The analogous equation with $8x+3$ imposes $x\ge0$. This leaves $n\le252$ affine variables and $m\le113$ equations; let $q$ denote their homogenizations.

For $k\ge2$ take coordinates $H,Z_{i,a}$ for $1\le i\le n$, $1\le a\le k+1$, put $C_i=Z_{i,1}$, and impose
\[
 q(H,C)=0,\qquad C_i Z_{i,a}=H Z_{i,a+1}\quad(1\le a\le k).
\]
The output $C_t$ vanishes if $H=0$. Otherwise write $C_i/H=v_i/h$ with $h>0$ and $(h,v_1,\ldots,v_n)$ primitive. The recurrence gives $H=\lambda h^{k+1}$ and $Z_{i,a}=\lambda h^{k+1-a}v_i^a$. The pure powers $h^{k+1},v_1^{k+1},\ldots,v_n^{k+1}$ have gcd one, so $\lambda$ is an integer. Now $C_t=\lambda h^kv_t$. At $h=1$ this belongs to $S$ by the affine presentation and closure under multiples. At $h>1$ it is divisible by a prime $k$th power. Every positive input in $S$ occurs with $h=\lambda=1$. The lattice in \eqref{s232:eq:cubic} has rank $[1+(k+1)n]+[kn+m]+3$. When $k=2$ this gives $1377$. Scaling the output by a positive integer leaves this rank unchanged, as required in the density construction below.

For the prime prescription use the same equations with $k=1$ and take the affine input set to consist of all composites together with the selected primes. The positivity constraint on $t$ gives $8h v_t-5h^2\ge0$. At $h\ge2$ one has $v_t\ge2$, so each nonzero $|\lambda h v_t|$ is composite. At $h=1$ the affine chart produces precisely the required inputs and their multiples. This gives the sharper rank $3n+m+4\le873$.
\end{proof}

\begin{corollary}\label{vD24:cor:local}
In the prime examples every integer top homology degree occurs after one suspension. After localization, any \(d\in\Z\) occurs over each subring \(\Z\subsetneq R\subseteq\Q\), in particular over \(\Z_{(p)}\) for every prime \(p\).
\end{corollary}
\begin{proof}
There are maps of degrees \(4\) and \(9\). Suspensions of maps out of \(M\) can be added using the suspension pinch map. Their effect on top reduced homology adds, giving degree \(9-2\cdot4=1\) and all integer multiples. Any proper overring of \(\Z\) in \(\Q\) contains \(1/p\) for some prime \(p\). Choose a map of degree \(p^2\), then postcompose on one localized sphere factor by degree \(d/p^2\). Such maps exist on the localized sphere by its defining universal property. The spaces here are simply connected finite complexes. The same argument at a prime using a degree prime to it applies to completed spheres.
\end{proof}
For the target \((S^2)^r\), the first value of \(r\) allowing a noncomputable ordinary degree set is \(r=3\). For \(r=1\), a closed oriented surface maps to the two-sphere with degree one by collapsing the complement of a disk. For \(r=2\), on a closed connected oriented four-manifold \(W\), every integral square-zero class is spherical: the quaternionification in Lemma~\ref{s232:lem:spherical} is classified by \(c_2\) on a four-complex. Hence \(D(W,S^2\times S^2)\) consists of the pairings of isotropic vectors in the free integral intersection lattice. A definite or zero form gives \(\{0\}\). The odd form \(I_{1,1}\) gives \(2\Z\) by its two isotropic lines. Every other indefinite unimodular lattice has isotropic vectors of pairing one: an even such lattice contains a hyperbolic plane, and in an odd diagonal lattice one may take two isotropic vectors with one common coordinate and different opposite-sign coordinates. These give \(\Z\). This is also a consequence of Duan--Wang \cite{DW}. This minimality statement concerns the specified sequence of targets.

\section{Which densities occur?}
For positive degrees use natural density in \(\{1,2,\ldots\}\). A real number is \emph{left computably enumerable} if it is the limit of a computable increasing sequence of rationals.
\begin{theorem}\label{vD24:thm:density}
For the fixed target \(N=\sph\), the natural densities that exist for \(D(M,N)\cap\Z_{>0}\), \(M\in\src\), are exactly the left computably enumerable reals in \([0,1]\). At each positive such density the decision problem can have any prescribed computably enumerable Turing degree. Density zero forces the positive part to be empty. The logarithmic density always exists and the same classification holds for it.
\end{theorem}
\begin{proof}
Positive degree sets are computably enumerable sets of multiples. Davenport and Erd\H os \cite{DE} prove that the logarithmic density of any set of multiples exists and equals both its lower natural density and the supremum of the densities of its finite subunions of sets of multiples. Those finite densities are effectively counted modulo a common multiple. A nonempty set of multiples contains \(r\Z_{>0}\) for some \(r\), so its lower density is at least \(1/r\).

Fix a positive left computably enumerable \(\alpha\le1\). Choose \(m\ge1\) with \(1/2<m\alpha\le1\), for example \(\lfloor 1/\alpha\rfloor\). Put \(a=m\alpha\). This choice is existential for a specified real. Multiplying the linear form of Theorem~\ref{s232:thm:transfer} by \(m\) divides the density by \(m\) and preserves the Turing degree. We therefore construct a set of density \(a\) containing all squares of primes; use Theorem~\ref{vD24:thm:power} with \(k=2\). For \(a=1\) take all composites and choose the primes to have the desired Turing degree.

If \(a<1\), put \(\beta=-\log((1-a)\zeta(2))>0\). It is left computably enumerable. Write \(w_p=\log(1+1/p)\). Choose a computable sequence of distinct primes \(Q=(q_j)\), growing fast enough that \(\gamma=\sum_{q\in Q}w_q<\beta\) is computable by an effective tail bound. Choose a decidable set \(P\) of primes disjoint from \(Q\) with \(\sum_{p\in P}w_p=\beta-\gamma\). To do this, visit all remaining primes in order, accepting a prime whenever certified rational approximations show that adding its weight stays below the current lower approximation to \(\beta-\gamma\). Use bounded error tending to zero at each step and skip when the test fails. The partial sums stay below the target. If a positive gap remained, every sufficiently late prime would be accepted because \(w_p\to0\). This is impossible because the full remaining series diverges. Each prime requires only a finite decision, and the target sum is reached in the limit.

Let \(B\) be the union of the positive multiples of all \(p^2\) and the positive multiples of the primes in \(P\cup Q\). Since \(\sum_{p\in P\cup Q}1/p<\infty\), the elementary sieve and the union bound give
\[
 d(\Z_{>0}\setminus B)=\frac1{\zeta(2)}
                  \prod_{p\in P\cup Q}(1+1/p)^{-1}=1-a.
\]
Indeed finite prime conditions are independent by the Chinese remainder theorem, and the upper density of the omitted tail is bounded by the tails of \(\sum_p p^{-2}\) and \(\sum_{p\in P\cup Q}p^{-1}\), using counts of multiples up to each cutoff. Take a computably enumerable set \(E\) of the desired Turing degree. Retain the individual \(q_j\) in \(B\) exactly for \(j\in E\), keeping all their proper multiples. The removed set has density zero. The resulting set is computably enumerable and closed under positive multiples. Membership on composite integers is decidable by factorization, and the values on \(q_j\) recover \(E\). Its symmetric extension including zero satisfies Theorem~\ref{vD24:thm:power}. Finally \(S^6\) gives the empty positive part.
\end{proof}
Taking \(\alpha\) to be the halting probability \(\Omega_U\) of a fixed universal prefix-free machine \cite{Chaitin}, and choosing the decidable Turing degree, gives a single pair of smooth simply connected closed manifolds for which every proposed mapping degree can be decided, while the natural density of the positive answers is algorithmically random. The computable sequence of finite proportions in this example has no computable modulus of convergence.

\subsection*{Independent lower and upper densities}
\begin{theorem}\label{vD24:thm:oscillation}
For any left computably enumerable $0<\alpha\le\beta\le1$ and any computably enumerable Turing degree $\mathbf a$, the positive degrees to $N$ of a manifold in $\src$ can have lower natural density $\alpha$, upper natural density $\beta$, logarithmic density $\alpha$ and decision degree $\mathbf a$. In particular a decidable degree set can have upper density one and arbitrarily small positive lower density.
\end{theorem}
\begin{proof}
When $\alpha=\beta$ use Theorem~\ref{vD24:thm:density}. Otherwise choose $k\ge2$ so large that the multiples $B$ of prime $k$th powers have density $c=1-1/\zeta(k)<\alpha$. First choose a decidable set $R$ of multiples of density $\beta$ containing $B$ and infinitely many primes. For $\beta=1$ take all positive integers. For $\beta<1$ assign to each prime $p$ the weight
\[
 w_p=\log\frac{1-p^{-k}}{1-p^{-1}} .
\]
These positive computable weights tend to zero and their sum diverges. The increasing-prime selection used above chooses a decidable set $P$ with weight sum $\log((1-c)/(1-\beta))$: at each prime accept if an upper approximation to the new finite sum, with error tending to zero, is strictly below the current rational lower approximation to the target. The partial sums stay strictly below the target; a limiting positive gap forces every sufficiently late prime to be accepted, contradicting divergence. In particular infinitely many are selected. Since $w_p\sim1/p$, the selected reciprocal sum converges. Adding their multiples to $B$ gives $R$ with the desired density by the Euler product and a tail union bound.

For fixed $C>1$, the density of the multiples of the integers in $(u,Cu]$ tends to zero as $u\to\infty$. This follows by covering the interval by finitely many dyadic intervals and applying Erd\H os's divisor interval estimate \cite{Ford}. For given integral endpoints its density is computable by periodicity. Thus one can impose a large proportion of an initial segment at an arbitrarily small cost in eventual density.

Choose nondecreasing computable rationals $c<b_j\le\alpha$ tending to $\alpha$. Begin with $T_0=B$. At stage $j\ge1$ the provisional set $T_{j-1}$ is $B$ together with multiples of finitely many known elements of $R$. Its density $r_{j-1}$ is computable: separate the finite set of primes dividing the generators, count the relevant residue classes modulo their powers, and multiply the complementary proportion by the remaining Euler product for the $k$th-power exclusions. Maintain $r_{j-1}<b_j$ and find a rational $0<g<b_j-r_{j-1}$.
\begin{enumerate}
\item Choose $u_j>j$ beyond all previous block ends and reserved primes so that the density of multiples of $(u_j,(j+1)u_j]$ is below $g/4$. Adjoin the multiples of the elements of $R$ in this interval.
\item Reserve a prime $q_j\in R$ beyond the block, with $1/q_j<g/4$, and adjoin its multiples.
\item If $j\in R$ is not a reserved prime, test the density obtained by adjoining all its multiples. Adjoin them whenever a computed upper bound, accurate to $2^{-j}$, is below $b_j$.
\end{enumerate}
This gives $r_j<b_j$. Put $T=\bigcup_j T_j$. By Davenport--Erd\H os \cite{DE} its lower natural and logarithmic densities equal $\lim r_j$: each finite subunion of generators lies in some $T_j$, and finite subunions approximate the density of each $T_j$. If the limit were below $\alpha$, the permanent slack would eventually exceed $1/j+2^{-j}$. Every sufficiently large $j\in R$ would then belong to $T$: the density cost of its multiples is at most $1/j$, and reserved primes already belong. This contradicts $\operatorname{dens}(R)=\beta>\alpha$. At the block ends $x_j=(j+1)u_j$ we have
\[
 \frac{\#(T\cap[1,x_j])}{x_j}
 \ge \frac{\#(R\cap[1,x_j])}{x_j}-\frac{1}{j+1}.
\]
Since $T\subseteq R$, this proves the upper density $\beta$.

Membership in $T$ is decidable: a new generator after stage $j$ exceeds $j$, apart from the decidable baseline. No reserved prime $q_j$ divides another, and none was an earlier generator; when $R$ contains $1$, its multiples always fail the strict density test. Delete just the reserved prime $q_j$ for each $j$ outside a c.e. set $A$ of degree $\mathbf a$, retaining all its proper multiples. The resulting set $S$ is c.e. by enumerating its baseline, block and filler multiples, all proper reserved-prime multiples, and the $q_j$ for $j\in A$. Only a density-zero set was removed. Factoring an integer and computing the reserved-prime list shows $S\le_T A$, and $j\mapsto q_j$ gives the reverse reduction. Its symmetric extension with zero is closed under integer multiples and contains every prime $k$th power. Theorem~\ref{vD24:thm:power} realizes it.
\end{proof}

\section{A sphere that splits after suspension}
The same integral obstruction gives an extension problem with no variable target or source manifold.
\begin{theorem}\label{vD24:thm:retract}
There is a fixed \(M\in\src\) and a polynomially specified family of primitive classes \(s_n\in H_2(M;\Z)\), represented by smoothly embedded oriented two-spheres \(S_n\), with the following property. The possible degrees of restrictions \(M\to S^2\) on \(S_n\) are all integers if program \(n\) halts on input \(n\), and all integers except \(1,-1\) otherwise. Thus deciding whether \(S_n\) is a retract is undecidable, although every such inclusion splits after one suspension and at every prime.
\end{theorem}
\begin{proof}
Use the homogenized quadratic presentation of the halting predicate with parameter \(t\), homogenizer \(h\), and add \(hw=t^2\). The integral linear form
\[
 B_n=(1+2n^2)h-4nt+2w,\qquad h B_n=h^2+2(t-nh)^2
\]
takes value \(1\) precisely when an integral solution has \(h=1,t=n\). Indeed the identity forces \(h=0\) or \(1\), and \(h=0\) forces \(t=0\) and \(B_n=2w\). Conversely a halting witness with \(h=1\) extends with \(w=n^2\). The zero set is a cone, so value \(-1\) occurs precisely when \(1\) occurs.

Adjoin a disjoint alternative on symmetric five-by-five integer matrices \(Z\), using all two-by-two minors. Impose all cross-products between the two groups of variables equal to zero. On this alternative use \(B'=2\sum_{i=1}^4 Z_{ii}+3 Z_{55}\). A nonzero integral rank-one symmetric matrix is \(m bb^t\) with primitive integral \(b\) and integer \(m\), by the same primitive-factor argument. Thus \(B'\) has no value of absolute value one. Every positive even degree is represented by \(2\sum_{1}^4 b_i^2\) and every odd degree at least three by \(3+2\sum_{1}^4 b_i^2\), using Lagrange's four-square theorem. Negating the matrix gives the opposite sign.

Write all these constraints as \(Q_j(X)=0\). For this marked realization use the simpler triple cup cubic \(24\sum_j Y_jQ_j(X)\) and the same Wall data with \(p_1=0\). All square-zero classes satisfy \(Q_j(X)=0\), and every such integral \(X\) occurs with \(Y=0\). By Lemma~\ref{s232:lem:spherical} an integral class is realized by a sphere map exactly when it squares to zero. The homology functional \(B_n+B'\), extended by zero in multiplier coordinates, is primitive since its coefficients include \(2\) and \(3\). It gives the indicated \(s_n\). Hurewicz and smooth general position represent it by an embedded sphere. Equivalently use fixed basis spheres, integer multiples and disjoint tubes to obtain representatives effectively. Its normal bundle is trivial by spin and the classification of oriented real bundles on \(S^2\). Degree one on that sphere implies retraction by the homotopy extension property of its inclusion. Maps from the fixed alternative give degrees \(2,3\) on every \(S_n\), and hence a common suspended left inverse using their difference. For each prime one of these two degrees is a unit. Indeed for each proper overring of \(\Z\) choose an invertible prime \(p\); the fixed alternative includes degree \(p^2\).
\end{proof}
\part{All finite completions}

\section{Degrees after completion}\label{s236:sec1}

Let \(N=S^2\times S^2\times S^2\) with its product orientation. Let \(\M\) consist of the closed simply connected stably parallelizable smooth six-manifolds with free integral cohomology and \(b_3=0\). Write \(D(M,N)\) for the ordinary mapping degrees. Write \(D_p(M,N)\) for the degrees of maps \(M^\wedge_p\to N^\wedge_p\) between their Bousfield--Kan completions. A map acts by a scalar on the compatible top cohomology groups with \(\Z/p^n\) coefficients. This scalar belongs to \(\Z_p=\varprojlim_n\Z/p^n\). The completion maps give the cohomology identifications used here.

The integral set divides the problem into two cases. If \(D(M,N)\ne\{0\}\), all finite completions together record at most a divisor of its greatest common divisor, and each divisor can occur with that same integral set (Theorem~\ref{s236:thm:nonzero}). When \(D(M,N)=\{0\}\), a finite \'etale scheme and finitely many local conditions describe every possible profile, including the ramified primes (Theorem~\ref{s236:thm:zero}). The following common description away from finitely many primes will also enter the proof of that classification.

\begin{theorem}\label{s236:thm:main}
For every \(M\in\M\), there exist a finite Galois extension \(L/\Q\) and a finite \(G=\operatorname{Gal}(L/\Q)\)-set \(I\) such that outside a finite set of primes
\[
D_p(M,N)=
\begin{cases}
\Z_p,&\operatorname{Frob}_p \text{ fixes an element of }I,\\
\{0\},&\text{otherwise}.
\end{cases}
\]
Conversely, every such \(G\)-set occurs. The natural density among primes for which a degree-one map exists is \(\#\{g\in G:I^g\ne\varnothing\}/\#G\).
\end{theorem}

\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.67\linewidth}@{}}
\toprule
Setting & Conclusion\\\midrule
One prime \(p\) & \(D_p\) is \(\{0\}\) or \(p^e\Z_p\), computable from the integral cup form (Corollary~\ref{s236:cor:prime}).\\[3pt]
All primes & One source has \(D_p=\Z_p\) at every \(p\) and \(D=\{0\}\) over \(\Z\) and \(\Q\) (Theorem~\ref{s236:thm:example}).\\[3pt]
Any integral degree set & One connected sum preserves it and its degree sets over all subrings of \(\Q\), with \(D_p=\Z_p\) at every \(p\) (Corollary~\ref{s236:cor:add}).\\
\bottomrule
\end{tabular}
\end{center}

The distinction between inverting primes and completing at a prime is essential here. For a subring \(\Z\subseteq R\subseteq\Q\), write \(M_R\) for localization of a nilpotent space and \(D_R(M,N)\) for the degrees from \(M_R\) to \(N_R\). In particular \(M_{\Q}\) is the rationalization. We shall prove \(D_R(M,N)=\bigcup_{d\in D(M,N)}dR\). Thus the integral set determines all these localized sets. Theorem~\ref{s236:thm:example} exhibits new maps after completion even when \(D_\Q(M,N)=\{0\}\).

For example, fix the integral set $D=6\Z$. The nonzero case of the classification gives precisely four simultaneous profiles. Listing the ideals only at $2$ and $3$ determines the profile since all remaining ideals are $\Z_p$:
\[
\begin{array}{c|cccc}
 h &1&2&3&6\\ \hline
 D_2 &\Z_2&2\Z_2&\Z_2&2\Z_2\\
 D_3 &\Z_3&\Z_3&3\Z_3&3\Z_3
\end{array}
\]
One can therefore vary which of the two divisibility conditions survives completion while keeping every integral mapping degree fixed.

\section{Which classes come from the completed two-sphere?}\label{s236:sec2}

Let \(H=H^2(M;\Z)\), and let \(\mu(a,b,c)=\langle abc,[M]\rangle\) denote the integral triple cup form. Write \(H_A=H\otimes A\) and extend the cup products to \(A\). A class is spherical over \(A\) if it pulls back from the chosen generator of the relevant two-sphere. For \(A=\Z_p\), maps from \(M\) into a \(p\)-complete sphere can equivalently be taken from \(M^\wedge_p\) by the universal property.

\begin{lemma}\label{s236:lem:sphere}
Let \(M\in\M\). For \(A=\Z\) or \(A=\Z_p\), a class \(a\in H_A\) is spherical if and only if \(a^2=0\).
\end{lemma}
\begin{proof}
The fibre sequence \(S^2\to BU(1)\to B\Sp(1)\) identifies the obstruction to a lift with the quaternionic line of an integral class. After completion this is again a fibre sequence by the fibre lemma, since its base is simply connected \cite[Ch.~11]{MP}. Its middle term becomes \(K(\Z_p,2)\). Stabilization \(B\Sp(1)\to B\Sp\) has fibre with vanishing homotopy groups through dimension six, as the first step has fibre \(S^7\). The same holds on completion. In either case a class lifts precisely when the reduced quaternionification \(e(a)\) vanishes in \(\KSp^0(M)\otimes A\). For finite \(M\), identification with the completed cohomology theory follows by induction on its cells from the completed homotopy groups of the representing spectrum.

The edge invariant \(c_2(e(a))=-a^2\) detects the degree-four part of the Atiyah--Hirzebruch filtration. Indeed the quaternionic Hopf line over \(S^4\) gives the integral generator \(c_2\) up to sign. The reduced group has no lower filtration quotients. Thus if \(a^2=0\), then \(e(a)\) lies in filtration five. The next quotient vanishes because \(H^5(M;\F_2)=0\) by simple connectivity and duality. The degree-six quotient is zero at odd primes and is a quotient of \(H^6(M;\F_2)\) integrally and at \(p=2\). The spin pushforward detects this last quotient: for the class supported in a disk, the composite of extension to \(M\) and pushforward to a point is the coefficient Thom isomorphism. It remains to compute that pushforward.

For an integral \(b=c_1(L)\), quaternionification is applied to \([L]-1\). Quaternionification commutes with the spin pushforward since the complex Thom class is the complexification of the real spin Thom class. On degree \(-6\) coefficients it is reduction \(\KU^{-6}(\mathrm{pt})=\Z\to\KSp^{-6}(\mathrm{pt})=\Z/2\) by Bott periodicity. The spin index theorem and \(p_1(TM)=0\) therefore give
\[
 \operatorname{ind}(e(b))\equiv
 \langle\widehat A(TM)\big(\ch(L)-1\big),[M]\rangle
 =\frac{\mu(b,b,b)}6\pmod 2 .
 \tag{1}\label{s236:eq:index}
\]
This proves the integral assertion. For the symplectic index and quaternionic bundles on six-manifolds see \cite{AR,Gahlen}.

At \(p=2\) the class \(a\) need not be integral, and we justify extending \eqref{s236:eq:index}. Choose an integral basis \((a_i)\) with line bundles \(L_i\). For \(a=\sum_i t_i a_i\), \(t_i\in\Z_2\), the corresponding completed complex line class in \(\KU^0(M)\otimes\Z_2\) is
\[
 \prod_i(1+u_i)^{t_i},\qquad
 u_i=[L_i]-1,\qquad
 (1+u_i)^{t_i}=\sum_{j=0}^{3}\binom{t_i}{j}u_i^j .
 \tag{2}\label{s236:eq:line}
\]
Indeed each \(u_i\) has filtration two, so filtration eight vanishes. The line-class map is multiplicative under tensor product, also after completion. If the \(t_i\) are approximated modulo \(2^n\) by integers, the two values of that map differ multiplicatively by the \(2^n\)-th power of some unit \(1+u\) of filtration two. Its truncated binomial expansion tends to \(1\) uniformly in \(u\). This proves \eqref{s236:eq:line} by density, and gives the identity \(c_2=-a^2\) above by continuity as well. The same argument works at any \(p\).

Both quaternionification and pushforward extend continuously on the finitely generated completed groups. The polynomial \(\mu(b,b,b)/6\) is integral-valued by \eqref{s236:eq:index} before reduction modulo two and extends continuously to an integral-valued function on \(H_{\Z_2}\). Consequently the completed pushforward is its value modulo two. Since \(a^2=0\), we have \(\mu(a,a,a)=0\). The disk detector then gives \(e(a)=0\).
\end{proof}

\begin{corollary}\label{s236:cor:prime}
For each prime \(p\),
\[
 D_p(M,N)=\{\mu(a,b,c):a,b,c\in H_{\Z_p},\ a^2=b^2=c^2=0\}.
 \tag{3}\label{s236:eq:degrees}
\]
This set is \(\{0\}\) or \(p^e\Z_p\) for an integer \(e\ge0\), and the alternative and exponent are computable from \(p\) and the integral form. The integral analogue of \eqref{s236:eq:degrees} holds over \(\Z\).
\end{corollary}
\begin{proof}
The three factors of a map to \(N\) can be chosen independently, and the product of the generators is its top class. Apply Lemma~\ref{s236:lem:sphere}. The right hand side of \eqref{s236:eq:degrees} is closed under multiplication by \(\Z_p\), and a nonempty set of finite valuations has a least element. Existence of a triple of nonzero degree, and existence with prescribed value \(p^e\), are first-order conditions over the decidable valued field \(\Q_p\) \cite{Mac}. Decide the former, then search increasing \(e\) when a nonzero value exists.
\end{proof}

\begin{proposition}\label{s236:prop:localization}
For every \(\Z\subseteq R\subseteq\Q\),
\[
             D_R(M,N)=\bigcup_{d\in D(M,N)} dR .
\]
\end{proposition}
\begin{proof}
A sphere class \(a\in H_R\) squares to zero. Multiplying it by a positive integer unit \(s\in R\) clears its denominators, and \(b=sa\) squares to zero integrally since \(H^4(M;\Z)\) is free. By Lemma~\ref{s236:lem:sphere}, \(b\) is spherical. Maps of each degree in \(R\) exist on \(S^2_R\) by its localization and \(\pi_2\). Hence \(a\) is obtained by postcomposition of the localized integral map. Clearing the denominators of each of the three factors proves the inclusion in the displayed union. Postcomposition on one factor gives the reverse inclusion.
\end{proof}

\section{Frobenius and the local degree equation}\label{s236:sec3}

\begin{proof}[Proof of the forward direction of Theorem~\ref{s236:thm:main}]
In the lattice coordinates define the affine \(\Z\)-scheme
\[
 X=\{(a,b,c):a^2=b^2=c^2=0,\quad\mu(a,b,c)=1\}.
 \tag{4}\label{s236:eq:scheme}
\]
A nonzero \(p\)-adic degree gives a point of \(X(\Q_p)\) after dividing one factor by that degree. A point of \(X(\Z_p)\) gives degree one by \eqref{s236:eq:degrees}.

Partition \(X_{\overline\Q,\mathrm{red}}\) into finitely many disjoint smooth geometrically integral locally closed strata permuted by Galois. For instance take the smooth parts of the irreducible components off all their intersections, then repeat on the complement of smaller dimension. Let \(I\) be the resulting permutation set and choose a finite Galois extension \(L/\Q\) defining all strata. After removing finitely many primes, these strata and their descents to their fields of definition spread out to smooth schemes with geometrically integral fibres. This follows from finite presentation, generic smoothness and constructibility of geometric integrality of the fibres. Their degrees and the degrees of the omitted closed boundaries are uniformly bounded. For the Frobenius criterion for components in related settings see \cite[\S3]{LS}.

At a good unramified prime, a \(\Q_p\)-point belongs over \(\overline{\Q}_p\) to a unique stratum. The decomposition group must fix that stratum, hence its Frobenius fixes a point of \(I\). Conversely, a Frobenius-fixed stratum has a model over \(\Z_p\) at this prime: its field of definition embeds with local degree one, because the decomposition group lies in its stabilizer. For all sufficiently large \(p\), the Lang--Weil estimate gives an \(\F_p\)-point on its geometrically integral special fibre \cite{LW}. This applies to the locally closed smooth stratum because its omitted boundary has smaller dimension. A geometrically integral zero-dimensional stratum has one point of residue degree one. Smooth Hensel lifting gives a \(\Z_p\)-point \cite[Tag 0H74]{Stacks}. These implications give
\[
 X(\Q_p)\ne\varnothing\ \Longrightarrow\
 I^{\operatorname{Frob}_p}\ne\varnothing\ \Longrightarrow\
 X(\Z_p)\ne\varnothing
\]
for all sufficiently large \(p\). Equations \eqref{s236:eq:degrees} and \eqref{s236:eq:scheme} now give the asserted two alternatives, and Chebotarev gives the density.
\end{proof}

\begin{proposition}\label{s236:prop:poly}
For each monic integral polynomial \(f\) of positive degree there is \(M_f\in\M\) such that \(D(M_f,N)\) is \(\Z\) or \(\{0\}\) according as \(f\) has or lacks a rational root. At \emph{every} prime \(p\), \(D_p(M_f,N)\) is respectively \(\Z_p\) or \(\{0\}\) according as \(f\) has or lacks a root in \(\Q_p\).
\end{proposition}
\begin{proof}
Put \(d=\deg f\). Embed the projective zero set of its binary homogenization by the \(d\)-th Veronese embedding of \(\mathbb P^1\), in coordinates \(X_0,\dots,X_d\) corresponding to \(h^d,h^{d-1}t,\ldots,t^d\). Impose the quadratic minors of the rational normal curve and the square of the linear form giving the homogenized equation of \(f\). Denote these quadrics by \(q_j\) and put \(\ell=X_0\). Monicity excludes \(h=0\). Over every characteristic-zero field the nonzero solutions are precisely the scalar multiples of \((1,r,\ldots,r^d)\) with \(f(r)=0\).

On the integral lattice with coordinates \(X,u,v,(y_j)\) prescribe the diagonal triple cup cubic
\[
     G=6uv\ell(X)+24\sum_j y_jq_j(X).
 \tag{5}\label{s236:eq:cubic}
\]
Its polarization \(\mu\) has integer coefficients. The mixed \(uvX\) component has \(\mu(e_u,e_v,X)=\ell(X)\), is even with two equal inputs, and has diagonal divisible by six. For the second summand the polarized coefficients are even and the diagonal is divisible by six. Hence Wall's congruences
\(\mu(a,a,b)\equiv\mu(a,b,b)\pmod 2\) and
\(4\mu(a,a,a)\equiv p_1(a)\pmod{24}\) hold with \(p_1=0\). Wall's theorem realizes these data by a closed simply connected spin six-manifold with free integral cohomology and \(b_3=0\) \cite{Wall}. Its \(p_1/2\) vanishes because \(H^4\) is torsion-free, and this class detects its stable spin tangent bundle through dimension six.

A vector has square zero exactly when the gradient of \(G\) vanishes there, by duality and characteristic zero. The \(y_j\)-derivatives force \(q_j(X)=0\). Over a field where \(f\) has no root, all such vectors have \(X=0\), a linear subspace on which \(G\) and therefore its polarization vanish. All integral and completed degree triples over the respective rings have value zero. A rational root is integral and a \(\Q_p\)-root is in \(\Z_p\) by monicity. For that root, the vector \(X=(1,r,\ldots,r^d)\) extended by zeros and the two coordinate vectors \(e_u,e_v\) each have square zero. Their triple evaluation is one. Lemma~\ref{s236:lem:sphere} and Corollary~\ref{s236:cor:prime} give the assertions.
\end{proof}

For the converse in Theorem~\ref{s236:thm:main}, each transitive \(G\)-orbit is the set of embeddings of a stabilizer's fixed field. Choose an integral primitive element for each of these fields and translate the elements by integers to give disjoint root sets. The product of their monic minimal polynomials is separable and has root set isomorphic to \(I\). Outside finitely many primes, a \(\Q_p\)-root is equivalent to Frobenius fixing a root. Apply Proposition~\ref{s236:prop:poly}. The empty \(G\)-set is realized by \(S^6\).

\begin{research}
Can the full family of degree sets at all finite completions be held fixed while the integral degree set varies over every nonzero computably enumerable set closed under multiples compatible with that family?
\end{research}

\section{Integral degrees invisible at every finite completion}\label{s236:sec4}

\begin{theorem}\label{s236:thm:example}
There is \(H\in\M\) with \(b_2(H)=11\) such that
\[
 D(H,N)=D_\Q(H,N)=\{0\},\qquad D_p(H,N)=\Z_p\quad\text{for every prime }p .
\]
Over \(\mathbb R\) the scalar-extended cohomology has a triple of square-zero classes of product one.
\end{theorem}
\begin{proof}
The classical intersective polynomial
\((t^2-13)(t^2-17)(t^2-221)\) has no rational root and has a root at every finite prime \cite[\S2.1]{LeSp}. Indeed for odd \(p\nmid221\) one of \(13,17,221\) is a nonzero square modulo \(p\), by multiplicativity of the quadratic character. Its root lifts by Hensel's lemma. At \(p=13\) use \(17\equiv4\), at \(p=17\) use \(13\equiv8^2\), and at \(p=2\) use \(17\equiv1\pmod8\).

A smaller realization than the Veronese model uses three binary forms. In \eqref{s236:eq:cubic} set \(X=(h_i,t_i)_{i=1}^3\) and
\[
 q_i=t_i^2-d_ih_i^2,\qquad(d_1,d_2,d_3)=(13,17,221),\qquad
 \ell=h_1+h_2+h_3 .
\]
There are \(6+2+3=11\) lattice coordinates. Over \(\Q\) the sole common zero of the \(q_i\) is \(X=0\), so the triple products vanish as in Proposition~\ref{s236:prop:poly}. Over \(\Z_p\), in a block for which \(d_i\) is a square set \((h_i,t_i)=(1,\sqrt{d_i})\) and set the other blocks to zero. The triple with \(e_u,e_v\) gives one. Over \(\mathbb R\) the first block gives the same calculation. The assertion over \(\Q\) also follows from Proposition~\ref{s236:prop:localization}.
\end{proof}

\begin{corollary}\label{s236:cor:add}
For each \(M\in\M\), \(M'=M\# H\) belongs to \(\M\), has \(b_2(M')=b_2(M)+11\), and satisfies
\[
 D_R(M',N)=D_R(M,N)\quad(\Z\subseteq R\subseteq\Q),\qquad
 D_p(M',N)=\Z_p\quad\text{for every prime }p.
\]
\end{corollary}
\begin{proof}
In degrees two and four the cohomology of the connected sum is the direct sum, with componentwise cup square. Its triple form is the orthogonal sum. The manifold is spin with \(p_1=0\), has free integral cohomology, and \(b_3=0\); as above its stable tangent bundle is trivial. Lemma~\ref{s236:lem:sphere} permits independent choices of square-zero classes on both summands, so
\[
 D(M',N)=\{d+e:d\in D(M,N),\ e\in D(H,N)\}=D(M,N).
\]
Apply Proposition~\ref{s236:prop:localization} for \(R\). At every \(p\), postcompose the completed degree-one collapse onto \(H^\wedge_p\) by maps of the degrees in Theorem~\ref{s236:thm:example}.
\end{proof}
In particular, any prescribed decision complexity attained by the integral degrees persists even when the completed degrees contain every \(p\)-adic integer for every \(p\). The proof of this preservation and of Theorem~\ref{s236:thm:main} uses classical arithmetic and topology.

\section{The integral set and all finite completions}\label{s236:sec5}

We determine first the profiles compatible with a nonzero integral set. In the proof we use the elementary integral quadratic realization of the preceding part, in the following explicit form.

\begin{lemma}\label{s236:lem:divide}
If \(S=D(M,N)\), \(M\in\M\), and the positive integer \(g\) divides every element of \(S\), then \(S/g\) also occurs in \(\M\).
\end{lemma}
\begin{proof}
One can present \(S\) as the values of an integer linear form on the integral zero locus of finitely many homogeneous quadrics. Indeed introduce \(T\in H^{\otimes3}\), impose the \(2\times2\) minors of all three flattenings and, in each slot, impose the cup-square equations on each coordinate slice with the other two indices fixed. A nonzero solution is \(m\,a\otimes b\otimes c\) with \(a,b,c\) primitive integral and \(m\in\Z\): factor over \(\Q\) and use that their primitive tensor has coordinate gcd one. The slice equations impose \(a^2=b^2=c^2=0\). Thus the linear output \(\mu(T)\) has image precisely \(S\). Add a variable \(t\) and the homogeneous quadratic equation \((\mu(T)-gt)^2=0\). Its linear output \(\ell=t\) now has image \(S/g\).

For completeness, realize any such system \(q_j(X)=0\) with linear output \(\ell\) by modifying \eqref{s236:eq:cubic} to the cubic
\[
 6uv\ell(X)+24\left(\sum_j y_jq_j(X)+z\sum_j y_j^2+z^3\right).
\]
The same Wall congruences hold. The \(z\)-derivative forces \(y=z=0\) at every integral square-zero vector, and the remaining equations impose \(q_j(X)=0\), \(u\ell(X)=v\ell(X)=0\) and \(uv\ell=0\). For \(\ell\ne0\) at most one of the coordinates \(u,v,\ell(X)\) is nonzero. Every nonzero triple evaluation is therefore the product of an allowed output and two integers. All such products are allowed since the zero locus is closed under integral scaling. Conversely the two axes \(e_u,e_v\) give each \(\ell(X)\) itself. The zero-output case follows directly by the same calculation.
\end{proof}

\begin{theorem}\label{s236:thm:nonzero}
Fix a realized integral set \(S\ne\{0\}\), and put \(g=\gcd(S\cap\Z_{>0})\). The simultaneous completed profiles compatible with \(S\) are exactly
\[
                  D_p=h\Z_p\quad\text{for every prime }p,
                  \qquad h\ \text{any positive divisor of }g.
\]
All these realizations have \(D_R=\bigcup_{d\in S}dR\) for every subring \(R\) of \(\Q\).
\end{theorem}
\begin{proof}
Every \(d\in S\) yields an integral map, and hence \(d\Z_p\subseteq D_p\). By Corollary~\ref{s236:cor:prime}, \(D_p=p^{e_p}\Z_p\) with \(0\le e_p\le v_p(g)\). Taking \(h=\prod_p p^{e_p}\) gives a divisor of \(g\).

Conversely realize \(S/g\) by Lemma~\ref{s236:lem:divide}. For every prime \(p\) an element of \(S/g\) is a \(p\)-adic unit, so the completed degrees are all of \(\Z_p\). Multiply its entire integral triple form by \(g\) and realize the resulting data again by Wall's theorem with \(p_1=0\). All Wall congruences persist, and multiplication by a nonzero integer leaves the square-zero equations equivalent over \(\Z\) and \(\Z_p\). Triple evaluations therefore multiply by \(g\). We obtain integral set \(S\) and completed sets \(g\Z_p\). In the same way, scaling the triple form of Theorem~\ref{s236:thm:example} by \(h\) gives a manifold with zero integral set and completed sets \(h\Z_p\). In the connected sum, the proof of Corollary~\ref{s236:cor:add} works over both \(\Z\) and \(\Z_p\). It gives total integral set \(S\) and local sets \(g\Z_p+h\Z_p=h\Z_p\), since \(h\mid g\). Proposition~\ref{s236:prop:localization} gives the last assertion.
\end{proof}

To describe all profiles when the integral set is zero, let \(I\) be a finite \(G\)-set for \(G=\operatorname{Gal}(L/\Q)\), and define
\[
  B(I)=\{p : I^{G_p}\ne\varnothing\},
\]
where \(G_p\subseteq G\) is a decomposition subgroup at \(p\). Its conjugacy class makes this definition independent of the place above \(p\). Equivalently, \(B(I)\) is the set of primes at which the finite \'etale \(\Q\)-scheme corresponding to \(I\) has a \(\Q_p\)-point. This uses the entire decomposition group at a ramified prime.

\begin{theorem}\label{s236:thm:zero}
For \(D(M,N)=\{0\}\), the possible simultaneous completed degree sets are exactly
\[
 D_p(M,N)=
 \begin{cases}
   m\Z_p,&p\in B(I)\setminus F,\\
   \{0\},&p\notin B(I)\setminus F,
 \end{cases}
\]
where \(I\) is as above, \(F\) is any finite set of primes and \(m\) is any positive integer. All the displayed data may be prescribed together.
\end{theorem}
\begin{proof}
Use the scheme \eqref{s236:eq:scheme} and its disjoint Galois stratification. For \emph{every} \(p\), a nonzero completed degree gives a \(\Q_p\)-point, and the point lies on a stratum fixed by \(G_p\). Thus the set of primes of nonzero degree is contained in \(B(I)\). Theorem~\ref{s236:thm:main} proves equality outside a finite set and gives degree one there whenever the set is nonzero. Corollary~\ref{s236:cor:prime} absorbs the finitely many positive minimal valuations into \(m\).

For the reverse direction, let \(E\) be the finite \'etale scheme defined by \(I\). Choose a quaternion algebra over \(\Q\) whose finite ramification set is \(F\), using ramification at the real place if \(\#F\) is odd; the quaternion ramification theorem guarantees existence \cite[Thm.~14.6.1]{Voight}. Write \(C\) for its Severi--Brauer conic, so that \(C(\Q_p)\ne\varnothing\) exactly when \(p\notin F\). Let \(J\) be the finite root scheme of the intersective polynomial in Theorem~\ref{s236:thm:example}, and form the projective scheme
\[
                          V=E\times C\times J.
\]
It has no rational point, while \(V(\Q_p)\ne\varnothing\) exactly for \(p\in B(I)\setminus F\).

Embed \(V\) projectively. After a Veronese embedding, integral homogeneous quadrics \(q_j(X)\) cut out its points over fields of characteristic zero. Indeed take a Veronese degree \(d\) at least the maximum degree of homogeneous generators for its ideal. Impose the quadratic Veronese relations, and impose linear equations from the generators multiplied by all monomials that raise their degrees to \(d\). Squaring the linear equations and clearing denominators preserves the field-valued points. At least one such multiplying monomial is nonzero at any projective point, so the equations detect every original generator.

For each projective coordinate \(X_i\) apply \eqref{s236:eq:cubic} with \(\ell=X_i\). For every block the absence of rational points forces all integral degrees to vanish. The same argument over \(\Q_p\) gives only zero degrees when \(V(\Q_p)=\varnothing\). At a supported prime choose primitive \(\Z_p\) coordinates for a projective \(\Q_p\)-point. Some \(X_i\) is a unit. The \(i\)-th block has triple evaluation \(X_i\) and hence full \(\Z_p\) spectrum. The connected sum over all the finitely many coordinates therefore has zero integral set and full local set at every supported prime, with only zero elsewhere. Multiplying its entire triple form by \(m\) gives the indicated ideals. The empty support is also realized by \(S^6\).
\end{proof}

\begin{corollary}\label{res:232-21}
Among sources with \(D(M,N)=\{0\}\), the possible natural densities of primes at which degree one occurs are exactly the rational numbers in \([0,1]\).
\end{corollary}
\begin{proof}
Necessity follows from Theorem~\ref{s236:thm:main}. For \(0<a<b\), use
\(G=(\Z/2)^n\times\Z/b\), realized over \(\Q\) by a cyclic degree-\(b\) subfield of a cyclotomic field and independent quadratic extensions with distinct new ramified primes. Write \(a2^n=bs+k\), \(0\le k<b\), taking \(n\) large enough that \(s\ge1\) and \(s-1+k<2^n\). Take the disjoint union of the coset actions with stabilizers
\[
 0\times \Z/b,\qquad
 \langle v\rangle\times\Z/b\ \ (s-1\text{ choices of }v),\qquad
 \langle w\rangle\times 0\ \ (k\text{ choices of }w),
\]
using distinct nonzero vectors. Since \(G\) is abelian, the elements with fixed points are the union of these subgroups, of size \(bs+k=a2^n\). Their proportion is \(a/b\). Apply Theorem~\ref{s236:thm:zero} with \(F=\varnothing\) and \(m=1\). The empty action and a trivial singleton give the two endpoints.
\end{proof}

\part{The Hodge--Riemann conditions}

An integral class pulled back from $S^2$ squares to zero. The degree of a map to three copies of $S^2$ is consequently the triple product of three spherical square-zero classes. On a six-manifold a single cubic records both operations: its gradient cuts out square-zero classes and its polarization evaluates their triple products. A Lefschetz class places a further condition on the Hessian of this same cubic. We construct one with the required gradient, the prescribed evaluation, and a Hessian of signature $(1,b_2-1)$ at an integral class.
\begin{center}\small\begin{tabularx}{\linewidth}{@{}p{.38\linewidth}X@{}}\toprule
Prescribed input & What is preserved\\\midrule
Integral quadrics and an integral linear output & All signed degrees with coefficient one, including the unit degree (Theorem~\ref{s263:t:integers}).\\
A projective scheme over $\Q$ & The full reduced square-zero scheme with polarized rational cohomology (Theorem~\ref{s263:t:scheme}).\\\bottomrule
\end{tabularx}\end{center}

\section{Triple products and integral degrees}\label{s263:sec1}
\begin{theorem}\label{s263:t:integers}
Let $V\subseteq\Z^n$ be the common zero set of finitely many integral homogeneous quadrics, and let $\ell:\Z^n\to\Z$ be linear. There is a closed smooth simply connected stably parallelizable six-manifold $M$ with free homology and $b_3=0$ such that
\[
 D(M,(S^2)^3)=\ell(V).
\]
Its rational cohomology has hard Lefschetz over $\Q$ for an integral class and a pure Hodge structure of type $(j,j)$ in degree $2j$ satisfying the Hodge--Riemann relations. It admits an almost complex structure whose $\chi_y$ polynomial agrees with that Hodge diamond.
\end{theorem}
\begin{proof}
First make $\ell$ primitive if necessary by adjoining a coordinate $t$ subject to $t^2=0$ and adding $t$ to the output. To the original quadrics add $ux_i=vx_i=uv=0$ and call the resulting list $q_j(x,u,v)$, $1\le j\le m$. Set
\[
 Q_0=hw-\textstyle\sum_i x_i^2-u^2-v^2.
\]
Each integral tuple in $x,u,v$ admits a lift with $h=1$ and $w=\sum x_i^2+u^2+v^2$. On this enlarged lattice with multiplier variables $y_0,\ldots,y_m,z$, use the cubic
\[
 G=6uv\ell(x)+24\left(y_0Q_0+\sum_{j=1}^m y_j q_j-y_0\sum_{j=1}^m y_j^2
          +z\sum_{j=0}^m y_j^2-2y_0 z^2+2z^3\right).
\]
Its polarization is integral. The term with coefficient $24$ has polarized entries divisible by four and diagonal values divisible by $24$. The polarized trilinear form of $6uv\ell$ has integer entries in distinct slots and diagonal values divisible by six. Together these give Wall's parity and mod-24 congruences for $p_1=0$. Wall's theorem \cite{Wall} therefore realizes the displayed cubic on the chosen free lattice, with $b_3=0$ and $p_1=0$. The stable tangent class vanishes because $H^4$ is torsion free and $p_1/2$ detects stable spin bundles through dimension six.

One partial derivative controls the integral gradient locus:
\[
 \tfrac1{24}\partial_zG=\sum_{j=1}^m y_j^2+(y_0-2z)^2+2z^2 .
\]
Thus all multiplier variables vanish at every real stationary point. The other derivatives impose $Q_0=q_1=\cdots=q_m=0$ there. In $x,u,v$ the stationary vectors now project onto just three branches: $V$ with $u=v=0$, the $u$-axis, and the $v$-axis. The derivative of $uv\ell(x)$ is zero on each. Any triple of stationary vectors evaluates to zero unless it meets each branch, in which case the value is $uv\ell(x)$, the polarization cancelling the coefficient six. The padding variables $h,w$ contribute only terms with a multiplier, hence do not enter these triple evaluations. Since $V$ is a homogeneous cone, the multiples so obtained still belong to $\ell(V)$, and choosing unit vectors on the axes realizes every prescribed value.

To identify these evaluations with degrees, take a line bundle $L$ with $c_1(L)=a$ integral and $a^2=0$. Its quaternionification $L\oplus L^{-1}$ has vanishing $c_2$. On our simply connected six-manifold its only remaining stable obstruction lies in the top mod-two group of the Atiyah--Hirzebruch filtration of $KSp^0$. Indeed the filtration-five term is $H^5(M;\mathbb F_2)=0$, and spin pushforward detects the filtration-six term by excision on a disk. The quaternionic pushforward of $L-1$ is the mod-two reduction of its complex Dirac index $\langle4a^3-p_1a,[M]\rangle/24=0$. The quaternionic line is therefore stably trivial, hence trivial since stabilization $BSp(1)\to BSp$ has 6-connected fibre. Its line subbundle gives $M\to\PP^1$ pulling the generator back to $a$ up to orientation. This proves the degree equality.

Set $h=w=y_0=1$ and all other entries zero to obtain $\omega$ with $G(\omega)=24$. The $(h,w)$ block of $\operatorname{Hess}_\omega G/24$ is hyperbolic. All coordinates $x,u,v,y_1,\ldots,y_m$ contribute negative diagonal entries $-2$. The remaining Schur complement on $y_0,z$ is
\[
 \begin{pmatrix}-2&2\\2&-4\end{pmatrix}.
\]
It is negative definite. The full Hessian thus has one positive direction and is nondegenerate. By Poincaré duality this is precisely hard Lefschetz in degree two and the correct sign on the primitive cohomology. The volume is positive and odd cohomology vanishes, giving all the remaining relations for pure diagonal Hodge types.

Finally choose $x_0$ with $\ell(x_0)=1$ and $c=(x_0,1,1,0,\ldots,0)$ in coordinates $x,u,v$ and the remaining variables. Then $\int c^3=6$. The almost complex existence theorem for spin six-manifolds \cite[Prop.~8]{ST} allows $c_1=2c$. We obtain
\[
 c_1c_2[M]=24,\quad c_3[M]=2+2b_2,\qquad
 \chi_y(M)=1-b_2y+b_2y^2-y^3
\]
from $p_1=0$ and Hirzebruch--Riemann--Roch for the almost complex indices. These are the alternating column sums of the specified Hodge diamond.
\end{proof}
For the converse let $H=H^2(M;\Z)$ and let $\mu$ be its triple product. Use one variable $T\in H^{\otimes3}$. Impose all two-by-two flattening minors and, in each of the three directions, the cup-square equations on every coordinate slice obtained by varying that one index. A nonzero integral solution of the minors is $T=m\,a\otimes b\otimes c$ for primitive integral $a,b,c$: factor over $\Q$ and note that the tensor product of primitive vectors is primitive at each prime. Thus $m\in\Z$. In each direction one slice is a nonzero multiple of its primitive factor, so the extra quadrics enforce $a^2=b^2=c^2=0$. Conversely every such triple is allowed and $m$ may be absorbed into one factor. Evaluation by the integral linear form $T\mapsto\mu(T)$ now yields every degree, including zero. Consequently imposing the polarization and Hirzebruch-number conditions preserves the entire collection of degree spectra in this class.

\begin{research}
Which realizable cubic forms giving a nonrecursive prime part occur as the intersection form of a smooth complex projective threefold?
\end{research}

\section{A prescribed reduced projective scheme}\label{s263:sec2}
\begin{theorem}\label{s263:t:scheme}
Every projective scheme $X/\Q$ occurs, after reduction, as the entire reduced projective square-zero scheme of a closed smooth simply connected stably parallelizable formal six-manifold with $b_3=0$ and torsion-free cohomology. This cohomology admits an integral Lefschetz class over $\Q$ and a pure diagonal Hodge structure satisfying the Hodge--Riemann relations. Any set of rational values defined by an existential system of polynomial equations over $\Q$ also occurs as a ratio of two integral sphere evaluations with these same cohomological conditions.
\end{theorem}
\begin{proof}
A sufficiently high Veronese embedding gives $X$ a presentation by quadrics: homogenized defining equations become linear sections of the Veronese, whose ideal is generated by quadratic exchanges of monomials. Pass to another quadratic Veronese in the full space of symmetric matrices $W$. Linear conditions can be imposed projectively by multiplying each by all coordinates. Among the defining quadrics include
\[
 Q_0(W)=(\operatorname{tr}W)^2-\operatorname{tr}(W^2),
\]
which is a sum of principal rank-one minors with coefficient two. This form has Lorentz signature on real symmetric matrices of size $n\ge2$ and $Q_0(I)>0$. With the remaining quadrics $Q_i$, consider $F(W,y)=\sum y_iQ_i(W)+H(y)$ for a cubic $H$. Off $y=0$ the linear system spanned by the multiplier term and all $H$ has no base points. Bertini, normalizing the multiplier coefficient to one, gives a nonempty Zariski open on which all singular points lie on $y=0$. There the $y$-derivatives are exactly the $Q_i$; the reduced projective gradient scheme is $X_{\rm red}$.

At $W=I,y_0=1,y_i=0$ for $i>0$, the $W$ block of the Hessian is $A=\operatorname{Hess}Q_0$, and the mixed column in $y_0$ is $b=AI$. Take initially $H=-L y_0\sum_{i>0}y_i^2$. The $00$ entry of the Schur complement is $-b^{\mathsf t}A^{-1}b=-2Q_0(I)<0$. For $L$ sufficiently large the other diagonal block is $-2L\,\mathrm{id}$ plus a fixed matrix and the complement is negative definite. The volume stays positive. These strict real inequalities hold on a Euclidean open meeting the Bertini open in rational coefficients. Wall's theorem now applies after scaling the entire polarization by a suitable positive integer. The Hessian calculation gives hard Lefschetz and the signs as before; Miller's connectivity bound \cite{Miller} gives rational formality.

For the last assertion, homogenize a system defining the desired rational values together with its witnesses, and use its projective closure. On the homogenizing chart $D\ne0$ the output is a linear ratio $B/D$. Under each Veronese of degree $e$, the two coordinates $BD^{e-1}$ and $D^e$ preserve both this value and its denominator chart. They give linear evaluations on the final model. Clearing denominators realizes the markings by integral homology classes, then by disjoint embedded oriented spheres using Hurewicz and general position. The proof of Theorem~\ref{s263:t:integers} realizes every integral square-zero class by a sphere map, and rational directions can be cleared of denominators.
\end{proof}

\part{A decision procedure at equal Betti numbers}

\section{Bounded indices and mapping degree}\label{s234:sec1}
Let $X$ and $Y$ be simply connected finite complexes. We use integral homology, write $T_i(X)=\Tor H_i(X)$ and put $\Fh_i(X)=H_i(X)/T_i(X)$. For a rational homology equivalence $f:X\to Y$ define
\[
 I_i(f)=[\Fh_i(Y):\im\Fh_i(f)].
\]
Let $\Aut(X)$ denote the group of homotopy classes of homotopy self-equivalences of $X$. It acts on $[X,Y]$ by precomposition.
\begin{theorem}\label{s234:thm:index}
For positive integers $C_i$, the rational homology equivalences $X\to Y$ satisfying $I_i(f)\le C_i$ form finitely many $\Aut(X)$-orbits in $[X,Y]$. For each fixed $X$, an algorithm computes a finite list of representatives meeting every such orbit, given $Y$ and the bounds. Repetitions of an orbit are allowed. In particular, for fixed $X$ one can decide which prescribed integral image subgroups in all homological degrees can occur simultaneously for a rational homology equivalence.
\end{theorem}

For closed connected oriented $n$-manifolds write $D(X,Y)=\{\deg f:f:X\to Y\}$. A subset of $\Z$ is recursive if an algorithm answers membership on every input and terminates.
\begin{theorem}\label{s234:thm:degree}
Fix a closed simply connected oriented triangulated $n$-manifold $X$. For each closed simply connected oriented triangulated $n$-manifold $Y$ with the same rational Betti numbers, and each $d\in\Z$, membership $d\in D(X,Y)$ is decidable by one algorithm for this $X$. In particular $D(X,X)$ is recursive in every dimension. At any nonzero degree, there are only finitely many homotopy classes modulo precomposition by orientation-preserving homotopy self-equivalences of $X$.
\end{theorem}
The same proof applies to finite simply connected integral oriented Poincar\'e complexes of both CW and formal dimension $n$. Throughout, simple connectivity and the specified manifold or Poincar\'e conditions are promises on the input. All algorithms use finite simplicial descriptions for the inputs.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.60\linewidth}@{}}
\toprule
Input & Conclusion \\ \midrule
Bounds $C_i$ on homology indices & Finitely many orbits of rational homology equivalences (Theorem~\ref{s234:thm:index}).\\[2pt]
An integer $d$ at equal Betti numbers & Poincar\'e duality gives $I_i(f)\le |d|^{b_i(Y)}$ when $d\ne0$ (Theorem~\ref{s234:thm:degree}).\\[2pt]
A fixed source and a varying target & A finite list of remaining homotopy types can be tested against the source (Lemma~\ref{s234:lem:recognition}).\\
\bottomrule
\end{tabular}
\end{center}

L\"oh and Uschold prove that $D(X,Y)$ is computably enumerable for any fixed pair of oriented closed connected manifolds \cite[Proposition A.1]{LU}. The equal-Betti hypothesis in Theorem~\ref{s234:thm:degree} permits a negative decision as well. It is essential as a general guarantee. Theorem~\ref{s232:thm:all} realizes every computably enumerable set of primes as the prime part of $D(X,(S^2)^3)$ for a simply connected six-manifold $X$. Thus the complexity of a mapping-degree set can distinguish a pair from every self-pair of simply connected manifolds. More precisely, if a simply connected pair has nonrecursive $D(X,Y)$ then $b_i(X)>b_i(Y)$ for some $i$, since one nonzero-degree map already gives $b_j(X)\ge b_j(Y)$ for all $j$.

Sullivan's arithmeticity theorem describes the group of self-equivalences, and his rationalization theorem gives finite fibres on mapping sets \cite[Theorems 10.2--10.3]{Sullivan}. Theorem~\ref{s234:thm:index} concerns all rational equivalences with bounded homological indices. In its proof the finite possibilities come from integral homology bounds at successive relative Postnikov stages. The finiteness assertion requires no algorithm for recognizing homotopy type.

The index bound has a useful finite form already on a rank-two homology group. For absolute degree two, Poincar\'e duality forces a free image lattice $L$ to satisfy
\[
            2\Z^2\subseteq L\subseteq\Z^2.
\]
Reduction modulo two therefore leaves five candidates. The zero subspace gives index four, the three lines give index two, and the full plane gives index one. This count bounds the possibilities in a single degree; compatible maps must meet the bounds in all degrees simultaneously. The relative Postnikov stages impose this compatibility.

\section{The finite coefficient groups}\label{s234:sec2}\label{s234:sec:stages}
Write $n=\dim X$ and first compare all the rational Betti numbers of $X$ and $Y$, including degrees above $n$. If they differ, there is no rational homology equivalence. We can take $C_i=1$ in dimensions where the common Betti number is zero. This includes $i=n+1$ even if $Y$ has higher-dimensional cells. A simply connected complex of dimension at most one is contractible and the first theorem is immediate for such $X$. Assume $n\ge2$.

We construct a finite list of towers
\[
 E_n\longrightarrow E_{n-1}\longrightarrow\cdots\longrightarrow E_0=Y .
\]
Each $E_j$ is simply connected, has a simplicial model finite in every dimension, and is rationally homology equivalent to $Y$. We require the following factorization property. Every $f$ under consideration factors up to homotopy as $X\xrightarrow{g}E_j\to Y$ on some branch, with $g$ $(j+1)$-connected. The initial map is $1$-connected by the hypotheses.

\begin{lemma}\label{s234:lem:bound}
At the start of step $j$, let $p:E\to Y$ be the preceding projection, and assume $g:X\to E$ is $j$-connected with $pg\simeq f$. The group $A=\pi_{j+1}(E,X)$ is finite abelian and
\[
 |A|\le B_j(E):=|T_{j+1}(E)|\,C_{j+1}\,|T_j(X)|.
\]
The pair denotes the mapping cylinder relative to $X$.
\end{lemma}
\begin{proof}
Both $X$ and $E$ are simply connected. Relative Hurewicz gives $A=H_{j+1}(E,X)$. At $j=1$ the assertion follows also from absolute Hurewicz in dimension two and the long exact sequences. The relative homology sequence gives
\[
 0\longrightarrow \operatorname{coker} H_{j+1}(g)\longrightarrow A
 \longrightarrow \ker H_j(g)\longrightarrow0 .
\]
The kernel is a subgroup of $T_j(X)$ since $g$ is a rational homology equivalence. The map $\Fh_{j+1}(p)$ is injective. In its image lattice the index of the image of $f$ equals $I_{j+1}(g)$, so $I_{j+1}(g)\le I_{j+1}(f)\le C_{j+1}$. Thus the full integral cokernel has at most $|T_{j+1}(E)|C_{j+1}$ elements. Multiplication gives the bound.
\end{proof}

For every $E=E_{j-1}$, enumerate all finite abelian groups $A$ of order at most $B_j(E)$ and all classes $c\in H^{j+1}(E;A)$. Add to the tower the homotopy fibre $E'$ of a map $E\to K(A,j+1)$ representing $c$. This is the principal $K(A,j)$-fibration with class $c$. The groups, cohomology classes and simplicial models are computable by finite operations in every required degree. In the cocycle model, a simplex of $E'$ consists of a simplex of $E$ together with an $A$-valued $j$-cochain on its standard simplex whose coboundary is the value of the cocycle $c$. Since $A$ is finite there are finitely many choices. Integral homology in each degree follows from the finite chain groups in that degree and the next one. The fibre has zero positive rational homology, so the projection is a rational homology equivalence.

At $j=1$ the group $\pi_1(E')$ is a quotient of the finite abelian group $A$. Thus $H_1(E')$ detects it and we discard every branch on which it is nonzero. Higher fibres are simply connected. In the Moore--Postnikov factorization of an admissible $f$, the next fibre over $E$ is precisely $K(\pi_{j+1}(E,X),j)$, with constant coefficients because $E$ is simply connected. Its class is among those enumerated by Lemma~\ref{s234:lem:bound}. The lift $X\to E'$ is $(j+1)$-connected. Its branch survives the simple-connectivity test. This proves the factorization property inductively, using the ordinary relative Postnikov construction \cite[Ch.~IX]{Whitehead}. At the last stage the lift $X\to E_n$ induces integral homology isomorphisms through dimension $n$.

\section{A finite complex at the last stage}\label{s234:sec3}
Discard every terminal $E$ whose integral homology through $n$ differs from that of $X$. We construct a finite simply connected complex $Z$ and a map $j:Z\to E$ which is $n$-connected, induces homology isomorphisms through degree $n$, and satisfies $H_i(Z)=0$ for $i>n$.

Begin with the finite $n$-skeleton $E^{(n)}$. Its map to $E$ is a homology isomorphism below $n$ and is surjective in degree $n$. The kernel $K\subset H_n(E^{(n)})$ is free abelian and is generated by the boundary classes of the $(n+1)$-simplices of $E$. Integer normal form computes a basis of $K$ together with expressions in these generators. Each basis element is represented by a sphere map into $E^{(n)}$, obtained by summing the attaching spheres using the pinch map. These sphere maps come with nullhomotopies in $E$. Attach one $(n+1)$-cell along each basis element and extend the map to $E$, using the specified nullhomotopies. Independence of the boundaries gives $H_{n+1}(Z)=0$. The map $j$ thus has the required homological properties. Both spaces are simply connected and relative Hurewicz gives $n$-connectivity. The finite cell attachments admit finite simplicial models.

Every map from the $n$-complex $X$ to $E$ lifts up to homotopy through $j$, by cellular obstruction theory. In particular, if $X\to E$ is the terminal lift of an admissible map, its lift $a:X\to Z$ induces an integral homology isomorphism in every degree. Whitehead's theorem gives a homotopy equivalence. Hence every admissible map lies in the orbit of a composite
\[
              X\xrightarrow[\simeq]{\ a\ } Z\xrightarrow{j}E\xrightarrow{p}Y .
\]
For one terminal $E$ and its chosen $Z$, all equivalences $a$ differ by precomposition with an element of $\Aut(X)$. This proves orbit finiteness. For effectiveness we must identify which finite complexes $Z$ admit the required $a$.

\section{Recognizing the fixed source}\label{s234:sec4}
\begin{lemma}\label{s234:lem:recognition}
Fix a simply connected finite complex $W$, and $m\ge\dim W$. The homotopy type of $W$ is recognizable among simply connected finite complexes $V$ of dimension at most $m$.
\end{lemma}
\begin{proof}
Choose $D\ge\max(2m+3,7)$. General-position embeddings in $\mathbb R^D$ and subdivisions give effective compact PL regular neighbourhoods $T(W),T(V)$. For a spine of dimension at most $m$, its regular neighbourhood $T$ has a handle decomposition of index at most $m$. Dually $(T,\partial T)$ has no relative handles of index below $D-m$. Thus $\partial T\to T$ is $(D-m-1)$-connected and preserves the $m$-type. The boundaries are closed simply connected PL manifolds.

If $V\simeq W$, then the equivalence is simple because both fundamental groups are trivial. The stable regular-neighbourhood theorem \cite[Theorem 17.11]{Ferry} gives $T(V)\cong_{\rm PL}T(W)$. In the other direction a PL homeomorphism of the boundaries identifies the $m$-types of $W$ and $V$. The resulting map $W\to P_mV$ lifts to $V$ up to homotopy, since $\dim W\le m$ and $V\to P_mV$ is $(m+1)$-connected. The lift is an integral homology isomorphism through $m$ by comparison with $P_mW\simeq P_mV$. Homology vanishes above $m$ on both finite complexes. Whitehead's theorem yields $W\simeq V$.

Apply the fixed-manifold recognition theorem of Nabutovsky and Weinberger \cite[Theorem 1]{NW} to the closed simply connected PL manifold $\partial T(W)$. Its algorithm decides whether $\partial T(V)$ is PL-homeomorphic to this fixed manifold. The two directions just proved finish the reduction.
\end{proof}

Apply Lemma~\ref{s234:lem:recognition} with $W=X$ and $m=n+1$. On every accepted branch, enumerate simplicial maps on subdivisions until finding a homology equivalence $a:X\to Z$. Such an $a$ is a homotopy equivalence by simple connectivity. Compute the indices of $pja$, discarding composites that exceed a bound. Equality of the rational Betti numbers above $n$ was checked at the outset, so these tests, together with full rank through $n$, detect rational homology equivalence in every degree. If a candidate has smaller rank in any degree it too is discarded. This yields the list of Theorem~\ref{s234:thm:index}. To test prescribed integral images, use their free indices as the bounds, rejecting inputs of insufficient rank. Compute the full image subgroups on the list by integer linear algebra. Precomposition by $\Aut(X)$ preserves each such subgroup.

\section{Signed degrees}\label{s234:sec5}
\begin{proof}[Proof of Theorem~\ref{s234:thm:degree}]
Take $n>0$ and $d\ne0$. If $f$ has degree $d$, Poincar\'e duality defines the integral umkehr map $f^!: H_i(Y)\to H_i(X)$. Naturality of the cap product gives
\[
 f_*f^!(u)=f_*\bigl(f^*(\operatorname{PD}_Y^{-1}u)\frown[X]\bigr)
           =d u .
\]
Thus $d\Fh_i(Y)\subseteq\im\Fh_i(f)$, proving $I_i(f)\le |d|^{b_i(Y)}$. Equality of Betti numbers makes $f$ a rational homology equivalence. Apply Theorem~\ref{s234:thm:index} with these bounds. On each representative compute its signed degree $e$. The top-homology signs of $\Aut(X)$ form a group $G_X\le\{1,-1\}$, so the represented orbit contributes precisely the degrees $eG_X$. This group is one fixed bit of data about the fixed source, and may be included in its algorithm. Test the finite list for $d$. If two maps in one orbit have the same nonzero degree, the self-equivalence relating them preserves orientation. This also proves the stated finiteness for oriented orbits. In positive dimensions a constant map realizes zero. The connected zero-dimensional case is immediate.
\end{proof}

The decision algorithm here is uniform in $Y$ and $d$ after $X$ has been fixed. No construction of a recognition algorithm for a varying $X$, nor a uniform computation of its sign group, is required. The finite-orbit statement precedes both uses of the fixed source. For a fixed simply connected closed manifold, both the degrees and their omissions can consequently be enumerated.

\section{A uniform algorithm for six-manifolds with equal second Betti number}\label{s234:sec6}
\begin{theorem}\label{s234:thm:uniform-six}
Let $X,Y$ range over closed simply connected smooth stably parallelizable six-manifolds with free integral homology and vanishing third Betti number. When $b_2(X)=b_2(Y)$, one algorithm decides from oriented finite triangulations of both manifolds and a signed integer $d$ whether $d\in D(X,Y)$.
\end{theorem}
\begin{proof}
Degree zero occurs by a constant map. Fix $d\ne0$. Cohomological transfer gives $f_!f^*=d$ for a map of degree $d$. The rational ranks agree, so $f^*f_!=d$ on the free group $H^2(X;\Z)$ as well. Enumerate the intermediate lattices $dH^2(X)\subseteq\Lambda\subseteq H^2(X)$ using the finite quotient. If $\mu_X,\mu_Y$ denote the integral triple products, a candidate $A:H^2(Y)\cong\Lambda$ must satisfy
\[
             \mu_X(Au,Av,Aw)=d\,\mu_Y(u,v,w).
\]
Grunewald--Segal's arithmetic-group orbit algorithm decides integral equivalence of these cubic tensors \cite{GSar}. Find a witness by enumeration whenever equivalence holds. Two identifications then differ by an integral automorphism of $\mu_Y$. The marked Wall--Jupp--\v Zubr classification realizes this automorphism by an orientation-preserving self-diffeomorphism of $Y$ because $p_1=w_2=0$ and $H^3(Y)=0$ \cite[\S1, Thm.~1 and Rem.~1]{OV}. Thus one $A$ per eligible lattice suffices.

Hurewicz and universal coefficients identify $A$ with a primary homotopy class $X\to P_2Y=K(\pi_2Y,2)$. Compute its obstruction to lifting to $P_3Y$ in $H^4(X;\pi_3Y)$. When it vanishes the lift is unique up to the necessary homotopy, because $H^3(X;\pi_3Y)=0$. Adjoin the degree by taking the map
\[
 Y\longrightarrow P_3Y\times K(\Z,6)
\]
given by truncation and the integral orientation class. Its homotopy fibre is $3$-connected. The candidate map from $X$ to this base is the constructed lift together with $d$ times the top class of $X$. The lifting-extension algorithm of \v Cadek, Kr\v c\'al and Vok\v r\'inek applies in this stable range, since $\dim X=6$ \cite{CKV}. For a finite base model, use a finite complex mapping $7$-connectedly to this product: beginning with a point, kill successive relative homotopy groups through degree seven by attaching finitely many disks. At each first nonzero degree relative Hurewicz gives a finitely generated relative homology group, computable in the effective Postnikov model. Representatives can be found by enumerating maps and checking their relative homology classes. Maps from the two six-complexes lift to this approximation uniquely up to homotopy and their relative connectivity through degree four is preserved. The finite candidates and the terminating lifting tests decide the requested signed degree.
\end{proof}

\part{Infinite cyclic covers and aspherical manifolds}

\section{Deciding degrees between mapping tori}
For an oriented Poincar\'e complex the degree of a map to another of the same formal dimension is its multiplier on the integral fundamental class. We write $D(X,Y)$ for the set of such signed degrees and $T_h$ for the mapping torus of $h$. Models may be finite simplicial complexes or effective finite CW descriptions convertible to these. Fibre and circle orientations orient the mapping tori.
\begin{theorem}\label{vD25:thm:tori}
Fix an oriented simply connected finite Poincar\'e complex $F$ of positive formal dimension and an orientation-preserving homotopy equivalence $h:F\to F$. Given a simply connected finite oriented Poincar\'e complex $F'$ of the same formal dimension with the same rational Betti numbers, an orientation-preserving homotopy equivalence $g:F'\to F'$ and an integer $d$, one can decide membership in $D(T_h,T_g)$. The fundamental class of $F'$ is part of its description.
\end{theorem}

\begin{center}\small
\begin{tabular}{@{}p{.38\linewidth}@{\hspace{.04\linewidth}}p{.52\linewidth}@{}}
\hline
\textbf{Input hypothesis} & \textbf{Consequence}\\[2pt]\hline
Fixed mapping torus with finite simply connected fibre & Uniform signed-degree decision at equal fibre Betti numbers (Theorem~\ref{vD25:thm:tori}).\\[3pt]
$\pi_1M=\mathbb Z$, expanding multiplier $k$ & Deck Jordan blocks impose powers of $|k|$ on the degree (Theorem~\ref{vD25:thm:expand}).\\[3pt]
\hline
\end{tabular}
\end{center}

Three ingredients of the proof handle the difference between ordinary mapping degrees and maps respecting monodromy.
\begin{lemma}\label{vD25:lem:conj}
Let $F$ be a fixed simply connected finite complex with chosen orientation class, and let $G$ denote the orientation-preserving subgroup of its group of homotopy self-equivalences. For each fixed $h\in G$, membership in its conjugacy class in $G$ is decidable on representatives of elements of $G$.
\end{lemma}
\begin{proof}
By Sullivan and Wilkerson the rationalization homomorphism from the full group of self-equivalences has finite kernel and arithmetic image in the rational points of a linear algebraic group \cite[Theorem 2.26]{BZ}. Restriction to $G$ still has finite kernel and arithmetic image $\Gamma$, since the orientation sign takes at most two values. Denote this homomorphism by $\rho$. Both $\Gamma$ and $G$ are finitely generated. Fix a faithful rational matrix representation, a finite list of generating maps for $G$ and their inverses, and their rational matrices. Input $b\in G$ can be expressed as a word by enumeration and by the homotopy decision algorithm of Filakovsk\'y and Vok\v{r}\'inek \cite[Theorem A]{FV}. Since $F$ is simply connected, pointed and free homotopy of pointed maps coincide, and a choice of basepoint adjustment makes the algorithm apply to general representatives. Thus $\rho(b)$ is computable.

For fixed $\Gamma$, the arithmetic subgroup data required by the Grunewald--Segal orbit algorithm \cite[Algorithm A]{GS} can be fixed as constants. In detail, take the finite-index intersection $\Delta$ with the integral points of the chosen ambient group. Fix generators of $\Delta$, finite coset transversals in both groups and the required finite index bounds. Membership in $\Delta$ among integral points is decidable by enumerating words in its generators in the finitely many cosets until the given matrix appears. The transversal of $\Delta$ in $\Gamma$ then decides membership in $\Gamma$ among rational matrices. The ambient equations and representation are rational and fixed. Apply the orbit algorithm to conjugation on the space of matrices. If $\rho(b)$ and $\rho(h)$ are in distinct $\Gamma$-orbits, reject. Otherwise find $z\in G$ with $\rho(zhz^{-1})=\rho(b)$ by enumeration. Fix a finite list, as maps, of all elements
\[
 C=\{aha^{-1}:a\in G,\ \rho(a)\rho(h)=\rho(h)\rho(a)\}
 \subseteq \rho^{-1}(\rho(h)).
\]
This list exists because the kernel is finite and $h$ is fixed. Then $b$ is conjugate to $h$ precisely when $z^{-1}bz$ equals a member of $C$. Indeed an integral conjugator differs from $z$ by an element whose rational image centralizes $\rho(h)$, and conversely each element of $C$ is an actual conjugate. Equality is decidable by \cite{FV}. The use of the fixed finite subset $C$ is nonuniform in $h$.
\end{proof}
\begin{lemma}\label{vD25:lem:lifts}
Given maps $u:F\to F'$ and $v:X\to F'$ between simply connected finite complexes, with $u$ a rational homology equivalence, a finite list meeting all homotopy classes of $b:X\to F$ satisfying $ub\simeq v$ is computable.
\end{lemma}
\begin{proof}
The homotopy fibre of $u$ is connected and all its homotopy groups are finite, by rational Whitehead, the long exact sequence, and finite generation of the homotopy groups of simply connected finite complexes. Its first group is a quotient of $\pi_2F'$. Use the relative Moore--Postnikov tower of $u$, built through dimension $\dim X$, using the effective tower and lifting algorithms in \cite[Proposition 2.1(c,d)]{MW}. The stages have constant coefficients: their bases are simply connected, since $F$ is simply connected and its comparison to each nontrivial stage is at least 2-connected. The initial base is $F'$. For each retained lower lift compute the obstruction and a lift when it vanishes. All other lifts are covered by modifying by the finite coefficient cocycles of the appropriate degree on $X$. A homotopy of a lower lift transports higher lifts along the stage fibration, so the resulting finite tree meets all classes. The comparison from $F$ to the final stage is sufficiently connected to lift every surviving map on $X$. To produce actual representatives, enumerate simplicial maps $X\to F$ on subdivisions and homotopies in the stage until a witness is found for each final lift. An effective simplicial target permits enumeration of witnesses. Each resulting map composes with $u$ to $v$ up to homotopy.
\end{proof}
\begin{proof}[Proof of Theorem \ref{vD25:thm:tori}]
A constant map gives degree zero. For $d\ne0$, the exact criterion is
\[
  kq=d,\qquad \deg u=q,\qquad g^k u\simeq uh
  \quad\text{for a map }u:F\to F'.
\]
Indeed the projections to $S^1$ identify the fundamental groups with $\Z$. A map inducing multiplication by $k$ can be straightened over the degree-$k$ circle map by homotopy lifting in a fibration model. Pulling back its target gives monodromy $g^k$. A fibre map and a homotopy in the indicated square glue across the mapping cylinder and give exactly the required existence test. The homology Serre spectral sequence in top total degree has the single term in bidegree $(1,\dim_{\rm PD}F)$, which gives the degree formula $kq$. When $k<0$ one can find a homotopy inverse of $g$ by enumerating maps and homotopies.

Try the finitely many signed factorizations of $d$. At degree $q$, Poincar\'e transfer gives $u_*u^!=q$ on integral homology. The Betti number hypothesis makes $u$ a rational homology equivalence. Its image indices on integral homology modulo torsion are bounded by $|q|^{b_i(F')}$. Theorem~\ref{s234:thm:index} computes finitely many maps meeting the orbits under precomposition by $\Aut(F)$. Select maps of signed degree $q$, composing representatives with a fixed orientation-reversing self-equivalence if $F$ has one and their degree is $-q$. The resulting $u_i$ meet every orbit of degree-$q$ maps under $G$.

For each $i$ apply Lemma~\ref{vD25:lem:lifts} to $u_i$ and $v=g^ku_i$. Keep lifts $b:F\to F$ that induce integral homology isomorphisms and preserve orientation. Whitehead's theorem puts them in $G$. Use Lemma~\ref{vD25:lem:conj} to test conjugacy to $h$. If $u_i a$ solves the square for $a\in G$, then $b=aha^{-1}$ appears up to homotopy in this test. Conversely any accepted $b$ supplies such an $a$ and $u_i a$ solves the square. All finite searches terminate.
\end{proof}

\begin{corollary}\label{vD25:cor:fg}
For each closed connected oriented triangulated manifold $M$ with $\pi_1M=\Z$ and every $H_i(\wtM;\Z)$ finitely generated as an abelian group, $D(M,M)$ is recursive.
\end{corollary}
\begin{proof}
Write $n=\dim M$; $n=1$ is immediate. The homotopy fibre of $M\to S^1$ is its simply connected $n$-dimensional universal cover. It has finite homotopy type. Indeed build a finite simply connected $n$-complex $Z$ with an $n$-connected map $Z\to\wtM$ by successively attaching finitely many cells to kill the first nonzero relative homotopy group. At each step relative Hurewicz identifies this group with finitely generated relative homology. The remaining $H_{n+1}(\wtM,Z)$ embeds in the free abelian group $H_n(Z)$, and all higher relative homology vanishes. Attach $(n+1)$-cells representing a basis of that free relative group. The exact sequence of the triple gives a homology equivalence, hence a homotopy equivalence by Whitehead. Fibration duality \cite[Theorem 1]{Gottlieb} makes the fibre an oriented finite Poincar\'e complex of dimension $n-1$. Since $M$ is oriented, the homology Serre spectral sequence shows that monodromy fixes the top homology of the fibre. Apply Theorem~\ref{vD25:thm:tori} to its mapping torus model. All source data are fixed.
\end{proof}

For an expanding action one can sometimes rule out a degree before constructing any map. Suppose a self-map multiplies the infinite cyclic fundamental group by $2$. A rational deck transformation on homology upstairs with a Jordan block of size two forces $4\mid d$ for every nonzero degree $d$ of this map, by Theorem~\ref{vD25:thm:expand}. A size-three block forces $8\mid d$. The block size records successive applications of the nilpotent part, so its divisibility test is stronger than the condition $2\mid d$ obtained from the base circle alone.

\section{An expanding action on the fundamental group}
\begin{theorem}\label{vD25:thm:expand}
Let $M$ be a closed connected oriented triangulated manifold with $\pi_1M=\Z$. Suppose a self-map $f$ of degree $d\ne0$ induces multiplication by $k$, with $|k|>1$. Then $k\mid d$. Let $m=|d/k|$, and let $T$ be a generator of the deck group acting on homology of the universal cover.
\begin{enumerate}
\item Every $H_i(\wtM;\Z[1/m])$ is a finitely generated $\Z[1/m]$-module. The quotient of $H_i(\wtM;\Z)$ by its abelian torsion is finite free, and the abelian torsion has bounded exponent.
\item The eigenvalues of $T$ on $H_i(\wtM;\Q)$ are roots of unity of order prime to $k$. For each complex Jordan block of size $s$, $|k|^{s}$ divides $|d|$.
\item If $|d|=|k|$, the lift from $M$ to its $|k|$-sheeted cover is a homotopy equivalence, and $D(M,M)$ is recursive.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $M_r$ be the cover corresponding to $r\Z$. The map lifts from $M_r$ to $M_{|k|r}$ with absolute degree $m$, by multiplication of degrees. This proves integrality of $m$. For each field $L$ of characteristic zero or of characteristic prime to $m$, Poincar\'e transfer gives $b_i(M_r;L)\ge b_i(M_{|k|r};L)$. Put $\Lambda_L=L[t,t^{-1}]$. The cellular chain complex upstairs is finite free over $\Lambda_L$ in each degree. The exact sequence for $t^r-1$, together with the free and torsion decomposition over this PID, gives
\[
 b_i(M_r;L)=r\,\operatorname{rank}_{\Lambda_L} H_i(\wtM;L)+O_{i,L}(1).
\]
Indeed the cokernel on $H_i$ and kernel on $H_{i-1}$ give the homology downstairs, and contributions of the torsion modules have bounded dimension over $L$. Comparing $r$ with $|k|r$ proves vanishing of the free rank. Thus $H_i(\wtM;L)$ is finite-dimensional over $L$.

The universal-cover lift $\widetilde f$ is proper because a compact fundamental domain has compact image and the action $t\mapsto t^k$ is proper. Its proper degree has absolute value $m$: the lift $M\to M_{|k|}$ induces an isomorphism of fundamental groups, so the pullback of the target universal cover is the source universal cover. Each preimage of a target point corresponds to exactly one preimage of a chosen lift with the same local degree; equivalently use local degree and excision. Compactly supported Poincar\'e duality then gives $\widetilde f_* \widetilde f^!=\pm m$ on ordinary integral homology. Consequently $U=\widetilde f_*$ is an automorphism on the finite-dimensional rational homology $V$. Since $UT=T^k U$, taking the $k$th power permutes the finite set of eigenvalues of $T$. Each such eigenvalue satisfies $\lambda^{k^a-1}=1$ for some $a>0$, including negative $k$.

Write $A=H_i(\wtM;\Z)$ and $B=A/\operatorname{Tor}_{\Z}A$. The group $A$ is a finitely generated module over the Noetherian ring $\Z[t,t^{-1}]$. On $V$ the deck characteristic polynomial is rational, monic, has integral coefficients because its roots are algebraic integers, and has constant term $\pm1$. It annihilates the torsion-free subgroup $B\subset V$. All Laurent powers of $T$ on $B$ therefore reduce to a fixed finite set of powers, so the finite Laurent-module generators of $B$ give a finite list of abelian generators. Thus $B$ is finite free. The torsion subgroup of $A$ is itself a finitely generated Laurent module and hence has bounded exponent, by taking a common multiple of the additive orders of its generators. For every prime $\ell\nmid m$, the space $A/\ell A$ injects into the finite-dimensional $H_i(\wtM;\mathbb F_\ell)$. The exact sequence onto the free group $B$ splits as abelian groups. Thus reduction of the torsion modulo $\ell$ is also finite. A bounded-exponent abelian $\ell$-group whose reduction mod $\ell$ is finite is finite: lift generators and iterate multiplication by $\ell$. This proves (1).

For the quantitative Jordan bound choose $a>0$ killing all deck eigenvalues and set $N=\log(T^a)$, using the finite logarithm polynomial on a unipotent matrix. For the maximal block size $s$ in $V\ne0$, $D=N^{s-1}$ has nonzero image $W$ of dimension $r$. The identity $UN=kNU$ gives $UD=k^{s-1}DU$. Both $\ker D$ and $W$ are preserved by $U$ and its inverse on $V$. Under the rational isomorphism $D:V/\ker D\to W$, the restriction $U|_W$ corresponds to $k^{s-1}\bar U$, where $\bar U$ is the quotient action. On the lattice $B/(B\cap\ker D)$, $\bar U$ has integral nonzero determinant. On $B\cap W$ the cokernel of $U$ is killed by $m$: proper transfer gives $mB\subseteq UB$, and the inverse image of $W$ under $U$ is $W$. Hence
\[
  |k|^{(s-1)r}\ \mid\ |\det(U|_W)|
       =|k|^{(s-1)r}|\det\bar U|\ \mid\ m^r .
\]
Taking valuations gives $|k|^{s-1}\mid m$, and the assertion holds for every smaller block as well.

When $m=1$ all integral homology groups upstairs are finitely generated. The surjective endomorphism induced by the degree-one-in-absolute-value proper lift on each of them is therefore an isomorphism. The lift $M\to M_{|k|}$ induces an isomorphism of fundamental groups, and the induced map of its simply connected universal covers is a homotopy equivalence by Whitehead. This proves the claimed equivalence. Apply Corollary~\ref{vD25:cor:fg} for the decision assertion.
\end{proof}

\begin{corollary}\label{vD25:cor:fibre}
Under the hypotheses of Theorem~\ref{vD25:thm:expand}, if $m=1$, a smooth $M$ of dimension at least six fibres smoothly over $S^1$. In dimension five it fibres topologically. In dimension four $M$ is homeomorphic to $S^1\times S^3$, so $D(M,M)=\Z$.
\end{corollary}
\begin{proof}
Theorem~\ref{vD25:thm:expand}(3) supplies the homotopy equivalence to the nontrivial finite cover required by Qin, Su and Wang \cite[Theorems B and E]{QSW}. Their geometric conclusions give the stated bundles and the oriented four-dimensional product. A degree-$d$ map of the circle times the identity on $S^3$ realizes every integer.
\end{proof}
If the integral homology upstairs fails to be finitely generated and some expanding self-map exists, part (1) implies that in some degree an abelian primary torsion subgroup is infinite. Its prime must divide $|d/k|$ for \emph{every} expanding self-map. Thus two expanding maps with coprime $|d/k|$ already imply recursive self-degrees. More generally, in the presence of a rational deck block of size $s$, each prime $\ell\mid k$ costs at least $s\,v_\ell(k)$ in $v_\ell(d)$.

\section{The aspherical virtually polycyclic case}
\begin{theorem}\label{vD25:thm:poly}
For each closed oriented connected triangulated aspherical manifold $M$ with virtually polycyclic fundamental group $G$, the nonzero self-mapping degrees are exactly the signed indices of finite-index isomorphic copies of $G$ in itself, with signs given by the corresponding homotopy equivalences to the covers. Membership in $D(M,M)$ is decidable.
\end{theorem}
\begin{proof}
A self-map of nonzero degree has finite-index image $H$ on $\pi_1$ since it lifts to the associated cover, whose ordinary top homology would vanish at infinite index. The surjection $G\to H$ has finite kernel by additivity of Hirsch length and equality of the Hirsch lengths of finite-index subgroups. A closed aspherical manifold group is torsion-free because it has finite integral cohomological dimension. The lifted map therefore induces an isomorphism on $\pi_1$ and is a homotopy equivalence of aspherical spaces. Conversely every group isomorphism to an index-$j$ subgroup is induced by an equivalence to its cover and supplies a signed degree of magnitude $j$.

For $d\ne0$, enumerate transitive permutation actions on $|d|$ letters, obtaining all covers of that index up to isomorphism. Use Schreier presentations and Segal's isomorphism algorithm \cite{Segal} to retain the isomorphic subgroups. On positive instances an explicit isomorphism can be found by enumerating Tietze witnesses. Find its realizing map by enumeration of maps and witnesses for the images of the fundamental group generators, using based models. Compute the signed degree on fundamental cycles. For a given cover all other signs differ by the orientation sign subgroup of $\Aut(G)$, one fixed bit of source data. This decides the specified sign, and the constant map supplies zero.
\end{proof}
In dimension three the complete degree-set description of Sun, Wang, Wu and Zheng \cite{SWWZ} already gives recursiveness for every fixed closed oriented three-manifold. For infinite cyclic fundamental group, the case of infinitely generated universal-cover homology with no applicable coprimality condition leads to the following question.
\begin{research}
For which fundamental groups is membership in the self-degree set uniformly decidable on closed manifolds with that fundamental group?
\end{research}

\end{document}